\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[a4paper,hmargin=24mm,top=24mm,bottom=26mm,footskip=12mm]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Global Sup-Norms below Local Convexity for Hecke--Maass Cusp Forms on SL\string_3(Z)},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Global sup-norms, spherical triality and adjoint L-values}
}
\newtheorem{theorem}{Theorem}
\newtheorem*{transfer}{Spherical transfer lemma}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\allowdisplaybreaks[1]
\title{Global Sup-Norms below Local Convexity\\
for Hecke--Maass Cusp Forms on \(\mathrm{SL}_3(\mathbb Z)\)}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{2027-01-02}

\begin{document}
\maketitle
\vspace{-1.3em}
\begin{abstract}
We prove the global bound
\(\|\phi\|_\infty\ll_\varepsilon(1+\lambda_\phi)^{3/4-1/400000+\varepsilon}\)
for every \(L^2\)-normalized spherical Hecke--Maass cusp form on
\(\mathrm{SL}_3(\mathbb Z)\), saving a power over the local exponent \(3/4\)
in the Laplace eigenvalue. The bound holds throughout the cusp, uniformly
at Weyl walls and for non-tempered parameters.
The product of the two simple-root heights determines where amplification
is effective. At small heights an angular estimate controls the contribution
of matrices with nearly equal singular values. As the heights increase,
more translates meet the support of the local kernel. We compensate for
this overlap by bounding the mass in a height box and applying Poisson
summation in the central coordinate separately on each shell.
Deep in the cusp the truncated Fourier expansion may retain just the four
sign choices of one positive pair of indices. To control the first coefficient
of a unit vector we give a proof of the finite adjoint bound
\(L(1,\pi,\mathrm{Ad})\gg_\varepsilon T^{-\varepsilon}\)
for \(T\asymp(1+\lambda_\phi)^{1/2}\). In the non-self-dual case we
specialize the regular elliptic comparison for triality over the Gaussian
field. In a positive Euler product the standard factor of the degree-eight
lift occurs with multiplicity 64. The poles have total order at most 63.
\end{abstract}

\phantomsection
\pdfbookmark[1]{The global bound}{intro}
\section*{The global bound}

Let \(X=\mathrm{SL}_3(\mathbb Z)\backslash\mathrm{SL}_3(\mathbb R)/\mathrm{SO}(3)\)
with a fixed invariant measure. A spherical Hecke--Maass cusp form on \(X\)
is a simultaneous cuspidal eigenfunction of the invariant differential
operators and the full Hecke algebra. We write \(\lambda=\lambda_\phi\)
for its eigenvalue under the nonnegative Laplacian
\(-\tfrac12\sum_{i,j}E_{ij}E_{ji}\) (trace pairing, with the scalar
direction acting trivially).

\begin{theorem}\label{thm:main}
Let \(\phi\) be such a form with \(\|\phi\|_2=1\). For every \(\varepsilon>0\),
\[
  \|\phi\|_{L^\infty(X)}
      \ll_\varepsilon (1+\lambda)^{3/4-1/400000+\varepsilon}.
\]
The implied constant is uniform in the joint spectral parameter.
\end{theorem}

The local bound with exponent \(3/4=(\dim X-\operatorname{rank} X)/4\)
allows the constant to depend on a compact subset of \(X\). Two difficulties arise as the
simple-root heights grow. More translates meet the local kernel, so we
pass from amplification to a bound for the mass on its support. When
both heights are of order \(\sqrt{1+\lambda}\), the truncated Fourier sum
may retain only one positive pair, with all four signs. Even a sharp
mean square for the Hecke eigenvalues then leaves the first coefficient
of a unit vector to be estimated.

\begin{theorem}\label{thm:adj}
Let \(\pi\) be the unitary level-one representation of
\(\mathrm{GL}_3(\mathbb A_{\mathbb Q})\) with trivial central character
associated with \(\phi\). For the finite adjoint function one has
\[
 L(1,\pi,\mathrm{Ad})
   =\operatorname*{Res}_{s=1} L(s,\pi\times\widetilde\pi)
   \gg_\varepsilon T^{-\varepsilon},\qquad
 T\asymp (1+\lambda)^{1/2}.
\]
\end{theorem}

For this family Theorem~\ref{thm:adj} also follows from the zero-free
region stated by Barez \cite[Theorem~1 and Proposition~5.1]{Ba} in a preprint.
We give the deduction at the start of Section~\ref{sec:6}, followed by
a separate proof from published results.

\paragraph{Earlier estimates.}
Marshall \cite[Theorem~1.1]{M} obtains the local exponent for regular
spectral directions on compact locally symmetric spaces. For the present
quotient, Holowinsky, Nowland, Ricotta and Royer \cite[Theorem~A]{HNRR}
save \(1/76\) on a fixed compact set for forms tempered at infinity
with \(|\nu_1-\nu_2|\ll1\) in their notation. Blomer and Maga \cite{BM}
obtain a compact-set saving in general rank. Blomer, Harcos, Maga and
Mili\'cevi\'c \cite[Theorem~1]{BHMM} treat minimal \(K\)-types at full
level on compact sets. Brumley and Templier \cite{BT} relate large
values in the cusp to Whittaker transitions. For the effect of finite
ramification in rank one see Saha \cite{Sa,Sa2}.

For arithmetically normalized forms tempered at infinity, Blomer, Harcos
and Maga \cite[Theorem~3]{BHM} prove the global exponent \(39/40\).
Their estimate permits approach to a Weyl wall. The remarks following
that theorem identify the additional adjoint factor for unit vectors.
Our two earlier estimates are \(7/8\) for the global sup-norm
\cite{PW} and \(23/64\) for the \(L^4\)-norm \cite{WP}. We recall the
strip and period estimates and the angular decay of the kernel in
Sections~\ref{sec:0}--\ref{sec:4}, and the oscillatory Whittaker estimate
in Section~\ref{sec:5.1}. The angular estimate of Wu and Peng
\cite[Lemma~5]{WP}, written here as \eqref{eq:7}, gains strength as the
singular values separate. We use it in an amplified count with growing
heights. Where this
count ceases to suffice, we need both a stronger mass bound and a
restriction on the central frequency at the scale of each shell.

\paragraph{Heights and spectral scales.}

Write \(g=n(x)a(y)k\), with \(n\) upper unitriangular, \(n_{12}=x_2,\ n_{23}=x_1,\ n_{13}=x_3\), and
\[
    Y=y_1y_2,\qquad a(y)=(Yy_1)^{-1/3}\operatorname{diag}(Y,y_1,1).
\]
Reduction allows us to assume \(|x_j|\le1/2,\ y_i\ge\sqrt3/2\). Write \(\mu_j=\beta_j+it_j\) for the
infinitesimal parameters, \(\sum\mu_j=0,\ t_1\ge t_2\ge t_3\), and
\[
 T=2+t_1-t_3\asymp(1+\lambda)^{1/2},\quad
 D=1+\min(t_1-t_2,t_2-t_3),\quad H=T^2D .
\]
The relation \(A\lesssim_\varepsilon B\) means that
\(A\le C_\varepsilon T^\varepsilon B\) for every \(\varepsilon>0\).
We absorb bounded spectra by cuspidal spectral finiteness and rapid decay.
For large \(T\), the following table gives upper bounds for \(|\phi|^2\)
as powers of \(T\), up to \(T^\varepsilon\). The constant \(C_*\) is fixed
and sufficiently large.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcl@{}}
\toprule
Height and spectral range & Exponent & Argument \\
\midrule
\(Y\le T^{37/50}\) & \(3-1/100000\) & Amplification (\S\ref{sec:2}) \\
\(T^{37/50}\le Y\le C_*T\) & \(119/40\) & Local mass and kernel (\S\S\ref{sec:1}--\ref{sec:4}) \\
\(C_*T\le Y\le T^{23/22}\) & \(3-1/396\) & Enlarged boxes (\S\ref{sec:4.1}) \\
\(Y>T^{23/22}\), \(D=O(1)\) & \(5/2\) & Short spectral gap (\S\ref{sec:5}) \\
\(Y>T^{23/22}\), \(\Re\mu=0\) & \(3/2\) & Adjoint value (\S\S\ref{sec:5}--\ref{sec:10}) \\
\bottomrule
\end{tabular}
\end{center}

The last two ranges overlap. All non-tempered parameters have \(D=1\).
In the last range the elementary Whittaker estimate already gives
squared exponent \(2\). The sharper entry uses no cancellation between
distinct Fourier coefficients.

The gain in the transition is easiest to see when
\(y_1\asymp y_2\asymp T^{1/2}\). Here the squared kernel norm costs
\(T^{13/4}\) and the mass parameter \(Z\) of Section~\ref{sec:1} is
of order \(T^{1/2}\). A mass bound of order \(Z^{-1/2}\) would just
recover \(T^3\). The exponent \(11/20\) in \eqref{eq:2} gives
\(T^{119/40}\) instead. The smaller saving in the first row comes from
the matrices nearest the compact group in the amplified sum.

\paragraph{\texorpdfstring{T\kern0.04em r}{Tr}iality and the arithmetic argument.}
Sections~\ref{sec:6}--\ref{sec:10} supply the adjoint estimate.
Gan \cite[Theorem~1.2]{Gan} constructs a weak adjoint lift by triality
under a discrete series hypothesis at a finite place. Gan, Shin and
Takanashi \cite[Corollary~3.11]{GST} give a weak lift for every cuspidal
input. Takanashi \cite[Theorem~A]{Ta} identifies its fibres up to twist
and duality and gives compatibility at every place.
The transfer we need is a special case of Chao and Dai
\cite[Theorems~1.3--1.4]{CD}. We follow their geometric cancellation,
Iwahori translations and spectral isolation
\cite[\S\S3--8 and Remark~9.2]{CD} in the spherical case over
\(\mathbb Q(i)\), where a single auxiliary place suffices.

We give the specialization here, using the strongly regular elliptic
part of the twisted trace formula and the unweighted spherical
fundamental lemma. Section~\ref{sec:8} treats the continuous spectrum
directly. The doubling theorem of Cai, Friedberg and Kaplan then gives
the degree-eight transfer. For the positive product in
Section~\ref{sec:10.4} we use the prime-power calculation of Barez
\cite[\S\S4--5]{Ba}. We include the proofs of the special cases we need.
Pham \cite[Theorem~1.3(c)]{Ph} gives a conditional adjoint lower bound
for regular algebraic polarizable cuspidal representations over totally
real or CM fields. These hypotheses do not cover the full spherical
family of Theorem~\ref{thm:adj}.

\setcounter{section}{-1}

\section{Preliminaries}\label{sec:0}

Both the kernel norm and the first Fourier coefficient depend on the
normalization of the same vector. We fix the measures and the spectral
and Fourier conventions together.

\subsection{Coordinates, spectral parameters and the Fourier expansion}\label{sec:0.1}

Write \(G=\mathrm{SL}_3(\mathbb R),\ K=\mathrm{SO}(3),
\Gamma=\mathrm{SL}_3(\mathbb Z)\), \(d^*v=dv/v\), \(e(x)=\exp(2\pi ix)\).
The density in triangular coordinates, up to a constant, is
\(Y^{-2}dx\,d^*y_1d^*y_2\,dk\), since the three upper root ratios have
product \(Y^2\). We give \(K\) Haar mass one and choose Haar measure
on \(G\) to induce the fixed measure on \(X\). For reduction take
a shortest primitive last row in the row lattice, then a shortest primitive
row in the projected rank two lattice perpendicular to it. Complete the
basis and reduce the upper coordinates successively by integral row
operations. The two shortest-vector tests give the displayed lower
bounds for the heights. The strip with bounded upper coordinates and
\(y_i\ge c>0\) has bounded overlap for each fixed \(c\). Indeed the
three diagonal lengths from bottom to top are comparable to the three
successive minima by considering the first nonzero row coefficient
and the triangular basis itself. The last row has boundedly many choices
by packing. For each such choice the projected second row has boundedly
many choices by the same argument in the plane. For a fixed projected
row the completions differ by integral triangular operations, with boundedly
many allowed lifts. The involution \(g\mapsto w_0 g^{-t} w_0\), with
\(w_0\) the reversing matrix, exchanges heights and takes the upper
coordinates to \((-x_2,-x_1,x_1x_2-x_3)\). It preserves the hypotheses
and the norm. We may translate back into the unit cube.

For a fixed form the function and all its right derivatives have a
polynomial bound in \(\|g\|+\|g^{-1}\|\) of degree independent of derivative
order. In fact on a ball of fixed radius around the identity apply
interior elliptic estimates to \(h\mapsto\phi(gh)\) on \(G\) (add the
compact-direction Laplacian to make the operator elliptic). Its local
squared norm is bounded by the overlap count, at most the number of
integral matrices in a box of side \(O(\|g\|\|g^{-1}\|)\). This suffices
for all Mellin transforms below. In a Siegel set rapid decay for a fixed
form also follows by Fourier inversion in the last column if \(y_1\)
is largest, or by the involution otherwise. The zero mode vanishes and
the two derivative scales for a row \((j,k)\) are proportional to
\(jY,(jx_2+k)y_1\), giving arbitrarily high inverse powers by differentiation.

Here are details fixing the joint eigenvalue convention. Denote by
\(E_{ij}\) the right differentiation \(g\exp(se_{ij})\), extending
trivially in the scalar direction. Put \(Z_j=z+E_{jj}+j-2\).
The row determinant with off-diagonal entries \(E_{ij}\) is
\[
 Z_1 Z_2 Z_3-E_{12}E_{21} Z_3-E_{13}Z_2E_{31}
 -Z_1 E_{23}E_{32}+E_{12}E_{23}E_{31}+E_{13}E_{21}E_{32}.
\]
It is central. Indeed for the entry matrix \(M\) the commutator with
\(E_{ij}\) is
\(\delta_{ja} M_{ib}-\delta_{bi} M_{aj}+(j-i)\delta_{ja}\delta_{bi}\)
in position \(ab\). For adjacent indices the repeated column cancels
by antisymmetry, and the repeated row gives the commutator
\([M_{ib},M_{ic}]=\delta_{bi} M_{ic}-\delta_{ci}M_{ib}\), canceled by
the last correction with the corresponding row order. Diagonal
commutators vanish by weight. These generators suffice.
On a left character \(e(mx_1+nx_2)\) and after removing \(Y\) the
radial operator is, for \(P=y_1\partial_{y_1},Q=y_2\partial_{y_2}\),
\[
 (z+Q)(z+P-Q)(z-P)+(2\pi n y_2)^2(z-P)+(2\pi m y_1)^2(z+Q). \tag{0.1}\label{eq:0.1}
\]
To see this replace a final lower field by its transpose on a spherical
function. A leftmost upper field on the diagonal acts by the character
times its diagonal ratio. The three-cycles vanish (commute the upper
fields if needed), and the disjoint diagonal fields commute with the
corresponding pairs. The eigenpolynomial is \(\prod(z+\mu_j)\), as
one also sees on the upper triangular power \(a^{\rho+\mu}\),
\(\rho=(1,0,-1)\). The coefficient of \(z\) in the operator equals
\(-1-\tfrac12\sum E_{ij}E_{ji}\). The constant term in this expression
is the shift from the Laplacian. Hence
\[
 \lambda=1-\tfrac12\sum\mu_j^2,\qquad 1+\lambda\asymp T^2.
\]
Here and below use the unconditional half-bound on the real parts,
also derived below. The rank-two joint eigenfunction benchmark is
\(T^{(5-2)/2}\), distinct from the ordinary single-Laplacian bound
\(T^{(5-1)/2}\).

If \(I(h)\) consists of the logarithms of the positive QR diagonal,
then
\[
 \int_K\phi(g k h)\,dk=\phi(g)\varphi_\mu(h),\qquad
 \varphi_\mu(h)=\int_K\exp((\mu-\rho)\cdot I(hk))\,dk.  \tag{0.2}\label{eq:0.2}
\]
Indeed average the upper triangular power on the left. Its triangular
projection is \(-I(h^{-1})\). For the substitution
\(k'=\kappa(hk)\) of the QR frame the Jacobian is
\(\exp(-2\rho\cdot I(hk))\), the determinant on lower entries modulo
upper triangular matrices, and \(I(h^{-1}k')=-I(hk)\). This gives
\eqref{eq:0.2} for the average of the power. Uniqueness follows by analytic
elliptic regularity and Taylor expansion on symmetric trace-free
matrices. A first nonzero difference term of positive degree would be
an invariant polynomial, hence a polynomial in the quadratic and cubic
elementary invariants by diagonalization. These are the principal symbols
of the two displayed central operators under trace duality. Applying
the conjugate polynomial in the operators at zero gives the positive
factorial-weighted squared coefficient norm, contradicting the eigenvalue
equations. This proves \eqref{eq:0.2} in general.

Taking the scalar product with the unit vector shows \(\varphi_\mu\)
is its unitary matrix coefficient. The flag substitution gives
\(\varphi_\mu(h^{-1})=\varphi_{-\mu}(h)\). Thus comparison of
eigenpolynomials gives \(\{\mu_j\}=\{-\bar\mu_j\}\). Either all
parameters are imaginary or two have the same ordinate and opposite
real parts. In the latter case \(D=1\).

To obtain the Whittaker expansion write the Fourier series in the last column
\((x_3,x_1)^t\). Every nonzero index is \(m(c,d)\) with \(m>0\)
and a signed primitive row. Complete the row to a matrix in
\(\mathrm{SL}_2(\mathbb Z)\) acting in the top block. It takes this
coefficient to the index \((0,m)\) with new heights \(y_1 r,y_2/r^2\),
\(r=|c(x_2+i y_2)+d|\), by the length of the transformed second row.
This coefficient has zero constant term in the new \(x_2\) by the
other cusp condition. Diagonal signs allow either sign for each index.
Thus the abelian coefficient at \((m,n)\), for positive indices, is
\[
 Y \mathcal{A}(m,n) f(m y_1,n y_2),\qquad W(u,v)=uv f(u,v),
\]
where the normalization of the \emph{unit vector} is included in \(\mathcal{A}\).
Precisely, for \(\Gamma_{\mathbb R}(s)=\pi^{-s/2}\Gamma(s/2)\),
\[
 \widehat f(s,t)=e^{\pi(t_1-t_3)/2}
 \frac{\prod_j\Gamma_{\mathbb R}(s-\mu_j)\Gamma_{\mathbb R}(t+\mu_j)}
      {\Gamma_{\mathbb R}(s+t)}.  \tag{0.3}\label{eq:0.3}
\]
The transform uses \(u^s v^t\) and multiplicative measure. Apply
\eqref{eq:0.1} to the projection and let \(F\) be its Mellin transform
after scaling and division by \(Y\). Put \(z=-s\) and then \(z=t\). The recurrences are
\(4\pi^2(s+t)F(s+2,t)=\prod(s-\mu_j)F(s,t)\) and
\(4\pi^2(s+t)F(s,t+2)=\prod(t+\mu_j)F(s,t)\).
Right derivatives give arbitrary decay in the larger variable times
a fixed polynomial at zero, since simple root fields multiply the
projection at the diagonal by \(2\pi i u,2\pi i v\). Thus the transform
is bounded on far right vertical planes. Its quotient by \eqref{eq:0.3} extends
by period two in each variable. With the other variable fixed its
growth on a period strip is polynomial times \(e^{\pi|\Im s|/2}\)
by Stirling. Moving the Fourier coefficient contours kills all
nonconstant modes. This proves \eqref{eq:0.3} up to the stated scalar. We have
\[
 |\phi(g)|\le 2\sum_{m,n\ge1}\frac{|\mathcal{A}(m,n)|}{mn}
       \sum_{(c,d)\ {\mathrm{primitive}}} |W(m y_1r,n y_2/r^2)|.  \tag{0.4}\label{eq:0.4}
\]
More precisely for a completion with top row \((a,b)\) put
\(x'=\Re((a z_2+b)/(c z_2+d)),\ z_2=x_2+i y_2\).
With the signed primitive rows and \(m>0\), the exact summand for \(n\ne0\) is
\[
 \frac{\mathcal{A}(m,|n|)}{m|n|}\,
 W(m y_1r,|n|y_2/r^2)\,e\big(m(c x_3+d x_1)+n x'\big).
\]
Changing the completion shifts \(x'\) by an integer. In particular both signs
of the trivial primitive row must be retained. Absolute convergence follows below.

We recall the two parabolic unfoldings of \cite[\S6]{PW}.
The block action fixes \(h=y_1^2y_2\), and the measure is proportional to
\(dh\,dx_2\,dy_2/(h^2 y_2^2)\) times last-column measure. Integrate
over a reduced modular domain in \(x_2+iy_2\), using Parseval in the
last column. Unfolding the primitive rows yields the integral of
the sum of squares of the \((0,m)\) coefficients over the strip
\(0\le x_2<1\), up to the constant from signs. Indeed the rows
parametrize cosets modulo integral upper translations and the reduced
regions tile this strip twice. Any nonnegative weight in the reduced
coordinates pulls back under this unfolding. For the weight \(h^w\),
\(w>1\), the integral is finite. Unfolding to the full quotient gives
the multiplier \(\sum_{a\text{ primitive}}\|a g\|^{-3w}\) since the
last row has length \(h^{-1/3}\) at determinant one. This is bounded
by \(\|g^{-1}\|^{3w}\sum_{a\ne0}\|a\|^{-3w}\), and the form decays.
Parseval in \(x_2\) gives \(\int |f|^2(u^2v)^w d^*u d^*v<\infty\)
from any nonzero coefficient. Consequently \eqref{eq:0.3} is holomorphic for
\(\Re s>w,\ \Re t>w/2\). For absolute convergence apply H\"older
to \(|f|^{1-\eta}|f|^\eta\), using the polynomial bound with rapid
decay for the last factor and taking \(\eta\) small in the strict
inequalities. A real part \(-\sigma<-1/2\) would give an uncanceled
pole in \(t\) for \(1<w<2\sigma\) and \(s\) large. This proves the
half-bound. Alternatively one may use the bound of Luo, Rudnick and Sarnak
\cite[Theorem~1.2]{LRS}, namely
\(2/5\). We only need \(1/2\).

\subsection{Strip estimates in unit norm}\label{sec:0.2}

In the strip argument of \cite[\S6]{PW} and \cite[Lemma~1]{WP}
we first impose \(y_1\ge c\) in the reduced variables. Bounded overlap
controls the integral on this side. In the unfolded strip it suffices
that \(y_1\ge c,\ Y\ge c\), since the transformed first height is
\(y_1|c' z_2+d'|\) and is at least \(\min(y_1,Y)\).
The smaller region is independent of the period variable, so Parseval
in \(x_2\) gives
\[
 \sum_{m,n\ge1}|\mathcal{A}(m,n)|^2\int_{y_1\ge c,\ Y\ge c}
 |f(m y_1,n y_2)|^2d^*y_1d^*y_2\ll_c1 .
\]
The involution above gives the same estimate on
\(y_2\ge c,\ Y\ge c\) since it interchanges the abelian projections
up to signs. Taking \(c\le\min(c_1,\sqrt{c_1})\) yields
\[
 \sum_{m,n}|\mathcal{A}(m,n)|^2\int_{uv\ge c_1 mn}|f(u,v)|^2d^*u d^*v
 \ll_{c_1}1 .  \tag{0.5}\label{eq:0.5}
\]
This bound uses both parabolics.

For this calculation only, put \(B=TD\). To recover the coefficients
with \(mn\ll B\) from \eqref{eq:0.5}, we need a fixed proportion of the
weighted mass in an interval \(uv\asymp B\). For each fixed integer \(k\ge 2\),
\[
 I_k=\int |f|^2(uv)^{2k}d^*u d^*v
       \asymp B^{2k} H^{-1}(1+\log(T/D)).  \tag{0.6}\label{eq:0.6}
\]
Indeed apply \eqref{eq:0.3} and Plancherel at \(s=k+ir,t=k-iz\). Write
\(\langle x\rangle=1+|x|\). By Stirling the squared transform
is comparable to
\[
 \frac{(\prod_j\langle r-t_j\rangle\langle z-t_j\rangle)^{k-1}}
      {\langle r-z\rangle^{2k-1}}
 \exp\!\left(-\frac{\pi}{2}
 [\sum_j(|r-t_j|+|z-t_j|)-|r-z|-2(t_1-t_3)]\right).  \tag{0.7}\label{eq:0.7}
\]
Opposite real parts at the same ordinate cancel in the powers.
For \(r\ge z\) the expression in brackets is comparable to
the sum of distances to \(r\in[t_2,t_1]\), \(z\in[t_3,t_2]\)
by its piecewise linear slopes. The other half is symmetric.
We can integrate on the unit enlargement of these ranges for the
upper bound, since the exponential absorbs all polynomial losses
on translating exterior unit boxes back to the endpoints. By
reflection suppose the lower interval is shorter. For
\(x=\langle r-t_2\rangle\ll T,\ y=\langle z-t_2\rangle\ll D\)
the two triple products are at most \(C T x(x+D)\) and \(C T yD\),
and \(\langle r-z\rangle\asymp x+y\) there. A dyadic box costs
\[
 \ll H^{k-1}
 \left(\frac{xy}{(x+y)^2}\right)^{k-1}
 (x+D)^{k-1}\frac{xy}{x+y}.
\]
For \(x\le D\) summing in the smaller scale first gives
\(O_k(H^{k-1}D^k)\). For \(x>D\) the cost per box is at most
\(C H^{k-1}y^k\), giving the logarithm. Conversely take
\(t_2-z\) in the middle third of the short gap when it exceeds
one and between zero and one otherwise. With \(r-t_2\) between
a quarter and half the long gap one gets \(\gg H^{k-1}D^k\).
When \(T/D\) grows, each disjoint dyadic interval
\(D\le r-t_2\asymp x\) below half the long gap gives this size,
since the triple products are then \(\asymp T x^2,T D^2\).
This proves \eqref{eq:0.6}.

The portions of \(I_3\) below \(cB\) and above \(C B\) are
bounded by \((cB)^2 I_2\) and \((CB)^{-2}I_4\), respectively.
Only the three moments at \(k=2,3,4\) are needed here.
The common logarithm lets us retain half the mass between fixed
multiples. There the weight is \(O(B^6)\), so the unweighted
integral is \(\gg H^{-1}\). In \eqref{eq:0.5} choose \(c_1 C_0\le c\)
to include this whole interval for \(mn\le C_0 B\). This gives
\[
 \sum_{mn\le C_0 B}|\mathcal{A}(m,n)|^2\ll_{C_0} H  \tag{0.8}\label{eq:0.8}
\]
for every fixed \(C_0\).

For the short coefficient sums we recall the prime multiplication
argument of \cite[\S7]{PW}. The prime Hecke rule in this convention is
\[
 \alpha_p \mathcal{A}(m,n)=\mathcal{A}(pm,n)+\mathcal{A}(m/p,pn)+\mathcal{A}(m,n/p),  \tag{0.9}\label{eq:0.9}
\]
with a zero for noninteger indices and the transposed rule for
the adjoint. To verify it, use upper Hermite representatives
with diagonal \(p\) in position one, two or three, and entries
above it running independently modulo \(p\). On the simple
characters the three substitutions are
\((x_1,p x_2),(p x_1,(x_2+j)/p),((x_1+j)/p,x_2)\).
The center is averaged over whole periods, using the other
residue in the last case. The changes \(p,1,p^{-1}\) of \(Y\)
cancel the multiplicities \(1,p,p^2\) and the divisor \(p\).
The involution gives the other rule. In particular for \(p\nmid mn\)
the three index multiplications by \((p,1),(1,p),(p,p)\)
have multipliers \(\alpha_p,\bar\alpha_p,|\alpha_p|^2-1\).
These are multipliers of Fourier coefficients. At least one has modulus at least \(1/2\). For \(X\le mn<2X\), use primes
up to \((B/X)^{1/2}\) not dividing the product. If the limit is
below \(T^\varepsilon\) use \eqref{eq:0.8} directly. Otherwise only \(O(\log T)\)
primes are lost, and each output in \eqref{eq:0.8} arises at most \(O(\log T)\)
times, by prime divisibility. We obtain, for \(1\le X\ll B\),
\[
 \sum_{X\le mn<2X}|\mathcal{A}(m,n)|^2
       \ll_\varepsilon T^\varepsilon H (X/B)^{1/2}.  \tag{0.10}\label{eq:0.10}
\]
We will also use \(|\mathcal{A}(m,n)|\le (mn)^4 |\mathcal{A}(1,1)|\).
Indeed \(|\alpha_p|\le(p^2+p+1)/p\) by Cauchy--Schwarz and
unfolding the two covers of equal degree. Induct in the index
product, solving \eqref{eq:0.9} or its transpose for the term of largest
product. The other products are at most \(mn\) when solving for
\(\mathcal{A}(pm,n)\), and \(p+1+p^{-1}+2\le p^4\). In particular \eqref{eq:0.8}
gives a polynomial bound everywhere.

\subsection{\texorpdfstring{T\kern0.04em r}{Tr}uncating the Whittaker expansion}\label{sec:0.3}

Set \(M=(t_1-t_3)/2\), \(\nu=(\mu_1-\mu_3)/2\),
\(\mathcal{K}(w)=e^{\pi M/2}K_\nu(w)\). By the beta integral
\[
 W(u,v)=16uv(u/v)^{\mu_2/2}
 \int_0^\infty\mathcal{K}(2\pi u\sqrt{1+\ell})
 \mathcal{K}(2\pi v\sqrt{1+1/\ell})\ell^{3\mu_2/4}d^*\ell .  \tag{0.11}\label{eq:0.11}
\]
Indeed the Mellin transform of \(K_\nu(2\pi u)\) is
\(\Gamma_{\mathbb R}(s+\nu)\Gamma_{\mathbb R}(s-\nu)/4\)
by \(2K_\nu(w)=\int e^{\nu x-w\cosh x}dx\).
The last beta integral after removing \(uv\) has arguments
\((t+\mu_2)/2,(s-\mu_2)/2\), giving \eqref{eq:0.3}.
This formula also gives, for either type of parameter,
\[
 W(u,v)\ll (T+u+v+u^{-1}+v^{-1})^{C_1}e^{-c_2(u+v)}
                   \quad\text{if }\max(u,v)>C_2 T.  \tag{0.12}\label{eq:0.12}
\]
In the real integral with \(|\Re\nu|\le 1/2\), part of the exponential
absorbs \(e^{\pi M}\). The remaining factors
\(e^{-c u\sqrt{\ell}}, e^{-c v/\sqrt{\ell}}\) ensure convergence at the two ends.

In \eqref{eq:0.4} terms with \(\max(u,v)>C_2 T\) cost \(O_A(T^{-A})\)
for all fixed \(A\). Indeed for \(\max(u,v)\asymp L\)
one has \(r\gg1,\ r,m\ll L,\ n\ll L^3\), at most \(O(L^2)\)
rows, and \(u^{-1}\ll1,v^{-1}\ll L^2\). All polynomial losses
are absorbed by \eqref{eq:0.12}.

These bounds also give rapid truncation on any fixed polynomial height range,
with a sufficiently large polynomial cutoff for the indices. In particular this
holds inside all the rescaled strips below. From here on \(A\ge B\) denote
the ordered \emph{heights}, and the product of spectral scales is written \(TD\).

\section{Mass in a reduced height box}\label{sec:1}

The kernel estimate alone becomes too large when both simple-root
heights grow. We therefore bound the mass of the form on the projected
support of the kernel. A prime dilation gives the first gain. The point
of the argument is to retain that gain even when many prime Hecke
eigenvalues are small. In that case a second dilation introduces short
exceptional intervals, which we estimate on a periodic grid.

The normalized Fourier coefficients are
\(B_{m,n}(y)=\mathcal{A}(|m|,|n|) f(|m|y_1,|n|y_2)\) for \(mn\ne0\), and zero otherwise.
Write \(F_m(y;x)=\sum_{n\ne0} B_{m,n}(y)e(nx)\), \(m>0\). In the last-column Fourier
expansion this is the coefficient of the row \((0,m)\), divided by \(Y\), with \(x=x_2\).
Let \(\mathcal{G}_c(y)\) consist of the points on the period circle satisfying
\[
         y_1 |k(x+i y_2)+l|\ge c\qquad ((k,l)\in\mathbb Z^2\setminus\{0\}).
\]
We first recall the strip and prime rescaling estimates of
\cite[Lemmas~1--2]{WP}. In this section integrate in \(d\ell=d^*y_1d^*y_2\), and over a
full period in \(x\) unless restricted.
\[
\begin{aligned}
 \sum_m\int\!\!\int_{\mathcal{G}_c(y)}|F_m|^2\,dx\,d\ell &\ll_c1,\\
 \sum_m\int_{Y\ge c}\int |F_m|^2\,dx\,d\ell &\ll_c1,\\
 \sum_{m\le T^J}\int_{Y\ge Z}\int |F_m|^2\,dx\,d\ell
                       &\lesssim_{\varepsilon,J} Z^{-1/2}\quad(1\le Z\le T^J).
\end{aligned}  \tag{1}\label{eq:1}
\]
In the last line one may restrict to polynomial height ranges (both heights and their
reciprocals polynomially bounded), which is all we need. Indeed, in the first line the
column unfolding in Section~\ref{sec:0} takes the reduced restriction
\(y_{1,\mathrm{red}}\ge c\) precisely to \(\mathcal{G}_c\), by maximizing the imaginary part
in the plane. The estimate follows from bounded overlap. For the second line use the strip
argument for \eqref{eq:0.5}, including the dual unfolding.

For the third, after Parseval one may discard indices larger than a sufficiently large fixed
power on any such range, by \eqref{eq:0.12} and the polynomial coefficient bound after
\eqref{eq:0.10}. For arbitrary \(Y\ge Z\) one can also discard \(mn>T^{4}\), since
\(uv=mnY\) and \(\max(u,v)\ge\sqrt{mnZ}\). In this tail \(1/u,1/v\le\max(u,v)\), and
integrating the exponential bound over dyadic maxima costs at most logarithmic area per
scale. For the remaining pairs we use primes \(p\le\sqrt Z\) not dividing \(mn\).
If \(\sqrt Z\le T^\delta\), the second line suffices since
\(1\le T^\delta Z^{-1/2}\), with \(\delta\) inside the allowed loss.
Otherwise we lose only \(O_J(\log T)\) primes at each pair. One of the
three multiplications from \eqref{eq:0.9} has multiplier at least \(1/2\) in modulus.
Dividing the heights by the corresponding factors preserves \(d\ell\)
and leaves their product at least one. Each output pair occurs
\(O_J(\log T)\) times. The second line and the prime number theorem
now give the third.

The first dilation leads to the exponent \(1/2\) in the box estimate of
\cite[Lemma~3]{WP}. To go beyond this exponent, we use a second dilation
and keep track of the period variable. Consider now a fixed enlargement of a reduced box \(y_1\asymp A,\ y_2\asymp B,\ A\ge B,\ T^{37/50}\le AB\le CT\). Define
\[
                         Z=A^2B/T,\qquad T^{11/100}\ll Z\ll_C T.
\]
The squared mass of \(\phi\) in this enlargement satisfies
\[
                               \mathcal{M}\lesssim_\varepsilon Z^{-11/20}. \tag{2}\label{eq:2}
\]
The box may also include fixed compact right displacements. The preceding successive minima
characterization shows that this only enlarges the two height intervals by constant factors.

To see the domain needed for \eqref{eq:2}, apply column Parseval before unfolding the
primitive rows. A row \(m(k,l)\) replaces the heights by \(u=y_1 r,\ v=y_2/r^2\), where
\(r=|k(x_2+i y_2)+l|\). We need only \(m u\le C_0T\) for a sufficiently large fixed \(C_0\).
The absolute sum of the remaining Fourier terms is rapidly decreasing, by the dyadic tail
calculation after \eqref{eq:0.12}. In particular \(r\gg1,\ r\ll T/A\), and
\[
                   u\gg Z,\qquad uv\gg Z,\qquad u^2v\asymp TZ.  \tag{3}\label{eq:3}
\]
Here \(u\gg A\gg_C Z\). The column unfolding has bounded multiplicity for the enlarged
reduced plane domain. Dropping all restrictions in the period variable, it suffices to bound
the sum \(M_0\) of the full squared \(F_m\)-norms over a domain of \eqref{eq:3} with fixed
constants and polynomial height bounds. Take \(m\le T^J\) for a sufficiently large fixed
\(J\). In this domain and its rescalings all tails used below can be made \(O_L(T^{-L})\)
for any \(L\), by \eqref{eq:0.12} with polynomially many indices up to each dyadic maximum.
This allows us to discard the \(O_J(\log T)\) primes dividing each index product in sums of
squares.

The choice of prime scale must keep the exceptional intervals short
even when most prime eigenvalues are small. We take \(P=Z^{11/20}\) and primes \(P\le p\le 2P\). If at least half have
\(|\alpha_p|\ge1/2\), use \((pm,n)\) at \((u/p,v)\) for \(p\nmid mn\). Since \(uv/p\gg1\),
the second line of \eqref{eq:1} and prime divisibility give \eqref{eq:2}. Otherwise keep the
primes with \(|\alpha_p|<1/2\). For \(p\nmid m\) the full identity is
\[
 F_{pm}(u/p,v/p;x)=
       \alpha_p F_m(u,v/p;x)-F_m(u,v;px).  \tag{4}\label{eq:4}
\]
It follows by retaining the \(n/p\) term of \eqref{eq:0.9}. In the test only, remove the
modes divisible by \(p\) from \(F_m\), writing \(G=F_m^{(p)}(u,v;px)\). The full inner
product of \eqref{eq:4} with \(G\) on the circle is \((|\alpha_p|^2-1)\|G\|_2^2\), by the
adjoint Hecke identity for \(p\nmid mn\). This deletion is important for that equality.

Let \(E\) be the complement of \(\mathcal{G}_c(u/p,v/p)\), with fixed \(c>0\). For every \(x\),
\[
 \frac{1}{p}\sum_{j=0}^{p-1}1_E(x+j/p)
       \ll \frac{P^3}{Z^2}+\frac{P^3}{TZ}\ll_C Z^{-7/20}=:\eta.  \tag{5}\label{eq:5}
\]
Indeed \(u/p\gg1\) and tends to infinity. Bad points have a denominator \(1\le k\ll
P^2/(uv)\), and for each \(k\) lie in at most \(O(k)\) intervals of length \(O(P/(ku))\).
The grid fraction per interval is at most its length plus \(O(1/p)\). Summing gives
\(O(P^3/(u^2v)+P^3/(uv)^2)\). In particular \emph{every} \(1/p\)-periodic function loses at
most a fraction \(O(\eta)\) of its squared norm on \(E\).

Cauchy--Schwarz on the good set uses the left side of \eqref{eq:4}.
On the bad set we use its right side. Both \(G\) and the last summand have period
\(1/p\), so each of their restricted norms contributes a factor \(O(\sqrt\eta)\).
This accounts for the square on the last error below. Dividing by
\(\|G\|_2\) if nonzero and squaring gives
\[
 \|G\|_2^2\ll \int_{E^c}|F_{pm}(u/p,v/p;x)|^2dx
          +\eta\|F_m(u,v/p)\|_2^2+\eta^2\|F_m(u,v)\|_2^2 .
\]
After integration and summation over primes and \(m\), the first term costs \(O_J(\log T)\)
by the first line of \eqref{eq:1}, since \(pm\) has few prime divisors. Divide by the number
of retained primes. The left side controls \(M_0\) up to a constant and negligible tails,
since only primes dividing \(mn\) were lost. By \eqref{eq:1} the precise bound is
\(M_0\le C_{\varepsilon,J}T^\varepsilon
(P^{-1}+\eta(P/Z)^{1/2})+C\eta^2M_0+O_L(T^{-L})\),
where \(C\) is independent of \(T\). In the shorter notation this gives
\[
          M_0\lesssim_\varepsilon P^{-1}+\eta (P/Z)^{1/2}
                   +O(\eta^2 M_0)+O_L(T^{-L}).
\]
We absorb the term in \(\eta^2 M_0\) using its coefficient before
the loss in \(T\). The middle exponent in \(Z\) is \(-23/40<-11/20\). This proves
\eqref{eq:2}.

\section{Local reproduction and angular concentration}\label{sec:2}

A local reproducing kernel converts the mass of its projected support
into a pointwise estimate. The cost is the norm of the periodized
kernel, which depends on how often its translates meet and on their
correlation when two singular values nearly coincide.

For \(s\in G\) write \(a(s)\) for its ordered logarithmic singular values, \(r(s)\) for
their spread and \(d(s)\) for the smaller adjacent gap. A symbol \(a(y)\) with height
arguments still denotes the triangular diagonal. Put
\[
 k(h)=\chi(a(h))e^{-it\cdot a(h)},\qquad b_\mu=\int_G k(h)\varphi_\mu(h)\,dh .
\]
By \cite[Lemma~4]{WP}, we can choose \(\chi\) from finitely many regular patches arbitrarily near zero with
\(|b_\mu|\gg H^{-1/2}\). The shorter spectral gap determines how many
directions in the flag integral contribute by stationary phase.

Here \(d\) without an argument will temporarily denote a spectral
difference. For \(A=(a_1,a_2,a_3)\)
in a compact regular patch of the positive chamber near zero, in
the flag integral \eqref{eq:0.2} denote the first and third frame columns by
\(v,w\). After removing \(e^{it\cdot A}\) the phase at \(e^A\) is
\[
 L\log(\|e^A v\|/e^{a_1})+d\log(\|e^{-A}w\|/e^{-a_3}),
 \qquad L=t_1-t_2,\quad d=t_2-t_3.
\]
Assume \(L\ge d\), reversing and reflecting otherwise. Integrate
against a smooth nonnegative bump in \(A\) including the positive Cartan density.
The derivative along \((1,0,-1)\) is negative of size
\(J=L(1-v_1^2)+d(1-w_3^2)\) by the weighted averages of the diagonal
entries. Higher derivatives are \(O_j(J)\). Integration by parts
therefore gives \(O_N((1+J)^{-N})\). If \(L,d\to\infty\), rescale
\((v_2,v_3,w_2)\) at the four sign frames by \((\sqrt L,\sqrt L,\sqrt d)\).
Along any subsequence with \(d/L\to q\), the limiting phase is
minus one half the diagonal quadratic form with entries
\[
 1-e^{2(a_2-a_1)},\quad(1+q)(1-e^{2(a_3-a_1)}),\quad 1-e^{2(a_3-a_2)} .
\]
The integrated majorant is integrable in these variables. Outside
the charts the integral is negligible after multiplication by
\(L\sqrt d\), by integrating first in \(v\) when \(w\) is away from
the poles. The Gaussian integrals all have phase \(-3\pi/4\)
and positive size bounded below. They can be evaluated with a
vanishing Gaussian damping by the same integrated majorant.
If \(d\) stays bounded, choose the patch closer to zero so the
second phase term is smaller than \(1/10\), and scale the first
two coordinates only. The two-dimensional Gaussian has phase
\(-\pi/2\), with a nonvanishing average over the remaining circle.
This gives the stated lower bound by compactness. First choose a regular patch for all
sufficiently large shorter gaps. For the remaining bounded gaps take a second, sufficiently
small fixed patch. Real parts in the flag integral are bounded and the limiting amplitudes
in these calculations are positive. If the upper spectral gap is smaller use \(h\mapsto
h^{-1}\), reversing the coordinates of its ordered Cartan vector and negating them.

By \eqref{eq:0.2} and unfolding, for
\[
 P_g(x)=b_\mu^{-1}\sum_\gamma k(g^{-1}\gamma x),\qquad
 K(b)=|b_\mu|^{-2}\int_G k(h)\overline{k(bh)}\,dh ,
\]
we have
\[
         |\phi(g)|^2\le \mathcal{M}\|P_g\|_2^2,\qquad
         \|P_g\|_2^2=\sum_{\gamma\in\Gamma}K(g^{-1}\gamma g).  \tag{6}\label{eq:6}
\]
The first inequality follows by integrating \(P_g(x)\phi(x)\) without conjugation. It uses
only mass on the projected support. The same reproduction on a union of Hecke translates is
used in \S\ref{sec:2.2} with the full mass one.

We return to the spatial gaps \(r=r(b),\, d=d(b)\).
In our notation the angular estimate of \cite[Lemma~5]{WP} reads
\[
 |K(b)|\ll
 \begin{cases}
 T^3,&Tr\le1,\\
 (T^2/r)\min(1,\sqrt{r/T}/d),&Tr\ge1 .
 \end{cases}  \tag{7}\label{eq:7}
\]
A zero denominator in a minimum means that its other argument is taken. On the support \(r\)
is less than a sufficiently small fixed constant. Write \(h=U e^{a(h)}V^t\) and
\(J(h)=U\operatorname{diag}(t/T)U^t\). The phase \(\psi=t\cdot(a(bh)-a(h))\) has derivatives
of every positive order \(O_j(Tr)\) in \(h\) on this regular support, by removing the left
rotation of \(b\) and using smoothness. More explicitly, for \(r\) smaller than a fixed
neighborhood radius of the regular patch use a smooth extension of the Cartan phase and the
mean value theorem in the positive factor of \(b\). For larger \(r\) the uniform \(O_j(T)\)
derivative bounds on the two regular patches suffice. Its gradient bound \(|\nabla_h\psi|\le
Trq\) implies, for \(S=b^tb\),
\[
      \|[S,J(h)]\|\ll rq,\qquad
      |t_i-t_j|\,|(U^t S U)_{ij}|\ll Trq .  \tag{8}\label{eq:8}
\]
Indeed the derivative on right multiplication by \(\exp(sX)\) of the phase of a single
factor divided by \(T\), with positive sign, is the trace pairing with
\(V\operatorname{diag}(t/T)V^t=h^{-1}J(h)h\), by first variation. For \(bh\) that matrix
commutes with \(h^t S h\). Commute the difference with this matrix and cancel the compact
diagonal factors in the \(V\)-basis.

Set \(\theta=D/T,\ \Delta=d/r\). For \(Tr\ge1\) and
\(q\ge(Tr)^{-1/2}\), the fraction of \(U\)'s satisfying \eqref{eq:8} is
\[
               \ll(q^2/\theta)\min(1,q/\Delta).  \tag{9}\label{eq:9}
\]
For small \(q\), the spectral column separated from both others by order \(T\) is a unit
vector with residual \(O(q)\) for \((S-I)/r\) at its Rayleigh quotient. One spatial
eigenvalue is isolated with fixed gaps. In an eigenbasis a component of size \(\ge1/\sqrt3\)
selects an eigenvalue within \(O(q)\) of the quotient. Each other component times its gap to
that eigenvalue is \(O(q)\).

At the isolated line this costs area \(O(q^2)\), and the gap in the perpendicular
compression is \(\gg\Delta-O(q)\). Its off-diagonal is \(O(q/\theta)\), so the remaining
angle has measure \(O(\min(1,q/(\theta\Delta)))\) by the double-angle formula. At either
other line the area is \(O(q\min(1,q/\Delta))\) and the perpendicular compression has a
fixed gap, costing \(O(\min(1,q/\theta))\) in angle. These bounds imply \eqref{eq:9},
including when the short spectral difference is bounded since then \(q/\theta\gg1\) for the
\(q\ge (Tr)^{-1/2}\) used here. Larger \(q\) are harmless. At a spectral
coincidence the last rotation can be free, which is why we impose a lower bound on \(q\).

Cut at \(q_0=(Tr)^{-1/2}\) and dyadically above in gradient. Off the smallest region
repeated integration by parts with the gradient divided by its squared length costs
\(O_N((Trq^2)^{-N})\) on a shell \(q\), with \(h\)-cutoff derivatives \(O_j(q^{-j})\). Sum
using \eqref{eq:9} and \(|b_\mu|^{-2}\ll T^2D\) to get \eqref{eq:7}. The small \(Tr\)
estimate is by volume.

\subsection{Counting matrices with a small singular-value gap}\label{sec:2.1}

Set
\[
 \ell=1/100000,\qquad L_0=T^\ell,\qquad R_0=T^{-9/10}.
\]
We adapt the relative translate count of \cite[Lemma~6]{WP}.
The two points now coincide, but the amplifier introduces determinants
other than one. We track their effect on both the number of possible
blocks and the spacing of the last column.
Consider any one integral double coset with determinant \(m^3\), where
\(m\) is positive real, \(1\le m\ll L_0^2\). Evaluate the correlation \(K\) at
\(b=g^{-1}M g/m\) for integral members \(M\) of the coset.  In the amplified
case take \(Y\le T^{37/50}\) and separate \(r(b)\le R_0\).
In the unamplified case \(m=1\) we will also use the count at higher products.
Order \(y_1\ge y_2\) using the involution before setting up the
amplifier.

On the support, multiplying out \(M=mgbg^{-1}\) bounds the three
lower entries \(31,21,32\) by \(O(m/Y),O(m/y_2),O(m/y_1)\).
The diagonal entries are \(O(m)\) and the upper entries \(12,23,13\)
are \(O(my_2),O(my_1),O(mY)\). If \(y_1\le L_0^{10}\)
there are \(O(L_0^{210})\) matrices and \eqref{eq:7} costs at most
\(O(T^2/R_0)\) per matrix outside the near part. Otherwise the
last row is \((0,0,d_0)\). In a shell \(R/2<r(b)\le R\ll1\)
(where the upper constant can be any fixed support bound), we temporarily
use the letter \(A\) for a two-by-two block and write
\[
 b=\begin{pmatrix}A&z\\0&d_0/m\end{pmatrix},\qquad z=(w,v)^t.
\]
The off-block entries of \(bb^t-I\) give \(|z|\ll R\). If
\(y_2>L_0^{10}\), the upper block is triangular and its normalized
off-diagonal entry is \(O(R)\) by triangular factorization.
Otherwise its integral precursors have \(O(L_0^{50})\) choices.
In all, there are \(O(L_0^{60}(1+R y_2))\) choices for the block
and scalar. For each, \(v\) runs over a shifted mesh of step
\(1/(m y_1)\) and then \(w\) over one of step \(1/(mY)\).
The shifts may depend on the previous variables.

If \(d(b)\le h\le R\), interlace the eigenvalues of \(b^t b\)
with those of \(A^t A\). A fixed compression eigenvalue \(a\) lies
between the two close eigenvalues \(s,t\), and
\[
 \operatorname{tr}(b^t b)=s+t+1/(st)=2a+a^{-2}+O(Rh).
\]
Indeed both first derivatives are \(O(R)\) on this range. Hence
\(w^2+v^2\) belongs to two possible intervals of length \(O(Rh)\).
The resulting shell count is at most
\[
 C L_0^{100}(1+R y_2)
 \left[1+R y_1+Y\sqrt{Rh}+Y y_1 R h\right].  \tag{9a}\label{eq:9a}
\]
For each block the two mesh densities introduce one factor of \(m\)
apiece, absorbed together with the block count in \(L_0^{100}\).
To see the dependence on the heights, sum the horizontal chord lengths
at the mesh values of \(v\). Their integral is \(O(Rh)\) by area and their
total variation is \(O(\sqrt{Rh})\) by monotonicity on at most
four pieces for each annulus. This gives \eqref{eq:9a} including the rounding
error of one per row. For \(m=1\) drop \(L_0^{100}\) by using a
sufficiently large fixed constant as the triangularity threshold.

In the resulting bound \(A\) once again denotes the larger height.
For \(R\ge T^{-1}\) clip the gap at \(h_0=\sqrt{R/T}\).
Multiply \eqref{eq:9a} by \eqref{eq:7} first for \(d\le h_0\), then on dyadic shells
\(d\asymp h\ge h_0\). The last term of \eqref{eq:9a} cancels the factor \(1/h\),
and all other terms are largest at the clipped scale. Up to logarithms this costs
\[
 L_0^{100}(1+RB)\big\{(T^2/R)(1+RA)+T^{7/4}Y R^{-1/4}
                        +T^{3/2}YA R^{1/2}\big\}.  \tag{9b}\label{eq:9b}
\]
The \(L_0\) factor can be omitted for determinant one, with a fixed
bounded-height case as above. In the amplified range \(Y\le T^{37/50}\)
and \(R\ge R_0\), the three terms after expanding \(1+RB\), before
the \(L_0\) loss, cost at most
\[
 T^{29/10}+T^2Y,\qquad T^{7/4}Y(T^{9/40}+\sqrt Y),\qquad
 T^{3/2}Y^2,
\]
respectively. Thus even allowing \(L_0^{210}\) throughout,
the exponent is at most \(2.98+210\ell<3-\ell\), including
the bounded-height count.

\subsection{Amplification in the bulk}\label{sec:2.2}

We record the normalization. Let \(U_p\) be the sum over left cosets
of type \((1,1,p)\) divided by \(p\), with eigenvalue \(\alpha_p\).
The adjoint uses \((1,p,p)\) divided by \(p\), by unfolding the
finite correspondence in the other direction. Scalar matrices
are trivial. Denote the unnormalized sums of type \((1,m,m^2)\)
by \(C_m\), and those of types \((1,1,p^3),(1,p^3,p^3)\) by
\(E_p,E_p^*\). Both products below are the identities of
Holowinsky, Ricotta and Royer \cite[Theorem~A, \textup{(1.6)--(1.7)}]{HRR}.
Dividing each index-\(p\) operator by \(p\) in the first identity gives
\[
\begin{aligned}
 U_p U_p^*&=(1+p^{-1}+p^{-2})I+p^{-2}C_p,\qquad
\\
 C_p^2&=C_{p^2}+(p+1)(E_p+E_p^*)+(p+1)(2p-1)C_p
                         +p(p+1)(p^2+p+1)I.                     \end{aligned}\tag{9c}\label{eq:9c}
\]
In particular the eigenvalue of \(p^{-2}C_p\) is
\(|\alpha_p|^2-1-p^{-1}-p^{-2}\), whereas the mixed multiplier on
Fourier coefficients prime to \(p\) in Section~\ref{sec:0.2} is
\(|\alpha_p|^2-1\).
Products at coprime places concatenate the elementary divisors
with multiplicity one, by primary decomposition. For a check on
\eqref{eq:9c}, index-\(p\) sublattices are hyperplanes modulo \(p\).
The forward-backward composition either returns to the same
lattice or passes through the intersection of two neighboring
lattices. This gives the first formula. For the second use
\(C_p=(p U_p)(p U_p^*)-(p^2+p+1)I\).
Two successive index-\(p\) steps give type \((1,1,p^2)\)
once or \((1,p,p)\) with multiplicity \(p+1\).
Equivalently count intermediate lattices between endpoints of
two \(C_p\) steps as follows. Normalize determinant to one.
For endpoints \(\Lambda,\Lambda'\) any intermediate lies between
\(p(\Lambda+\Lambda')\) and \(p^{-1}(\Lambda\cap\Lambda')\),
has the same volume and differs from both endpoints. Conversely
these conditions suffice by elementary divisors in dimension three.
For relative exponents \((-2,0,2),(-2,1,1),(-1,-1,2),(-1,0,1)\)
the bounding quotient has elementary lengths respectively
\((0,2,0),(0,1,1),(1,1,0),(1,2,1)\). In the first case the
intermediate is unique, in the next two there are \(p+1\).
In the fourth count order \(p^2\) subgroups. There are \(p^2\)
cyclic and \(p^2+p+1\) elementary ones, then exclude both endpoints.
For equal endpoints there are \(p(p+1)(p^2+p+1)\) neighbors
(choose an intersection hyperplane, then a line in the corresponding
enlargement other than the original line). These exhaust the types.

If \(|\alpha_p|<1/2\) then \(1-|\alpha_p|^2>3/4\). Thus one of
\(U_p,\ p^{-2}C_p\) has eigenvalue of modulus at least \(1/2\)
since the latter has eigenvalue \(|\alpha_p|^2-1-p^{-1}-p^{-2}\).

We show that after deleting boundedly many primes in
\([L_0,2L_0]\), the total near contribution in the normalized
amplified inequality is \(O_\varepsilon(T^{3+\varepsilon}/L_0)\).
We fix \(g\) and consider all prime pairs at once. This order matters
because we need a common set of excluded primes before choosing the
amplifier. A near matrix satisfies
\(r(b)\le R_0\).

\begin{itemize}
\item If \(y_1>L_0^{10}\), the scalar \(d_0/m\) has modulus
  \(1+O(R_0)\) by the last row. Cubing shows \(|d_0|^3=m^3\)
  exactly. If \(y_2>L_0^{10}\) also, the matrix is triangular,
  each diagonal entry is \(\pm m\), and all three normalized
  off-diagonal entries are \(O(R_0)\). For a fixed diagonal
  the mesh gives at most one choice successively since
  \(mY R_0=o(1)\). With \(y_2\le L_0^{10}\) one needs only
  count near isometries of the two-dimensional block. The last
  column has at most one lift by the same mesh argument.
\item For \(y_1\le L_0^{10}\) we first exclude noncubes except for
  a bounded prime set. These arise only from \(U_p U_q^*\),
  \(p\ne q\), and have determinant \(p q^2\).
  Put \(Q=g^{-t}g^{-1}\) up to scale with norm one.
  Nearness gives
  \(M^t Q M=m^2 Q+O(m^2 R_0)\), and \(\|M\|\ll L_0^{23}\).
  If there are two independent determinant classes modulo cubes,
  stack the two systems of six linear equations on symmetric forms.
  Their joint kernel is nonzero. In fact each maximal minor is
  \(O(L_0^{300}R_0)\) by using \(Q\) as a unit column direction.
  A nonzero one is an algebraic integer in a field of degree at
  most nine and every conjugate is \(O(L_0^{300})\), contradicting
  the norm lower bound. Independence here means distinct unordered
  pairs of primes. The two real cube roots generate a degree-nine
  extension with nine choices of joint images. To see this adjoin
  a primitive cube root of unity first. The first cubic is irreducible
  by prime valuations, and an element of its cyclic extension with
  cube in the base field has to be an eigenvector for the generator,
  hence a base multiple of a power of the first radical. Valuations
  exclude this for the other radical. Conjugating a nonzero joint
  eigenvector therefore gives nine distinct joint eigenvalue pairs
  on a space of dimension six. These vectors are independent by a
  generic linear combination of the two operators. This contradiction
  leaves at most one unordered pair to delete.
\end{itemize}

In the remaining cases of dimension \(j=2\) or \(3\), a single rational
positive form for all near cube matrices will give such a common set.
In dimension two we start with the inverse Gram form of the upper block
of \(g\), dropping the scalar. Indeed, the block of the normalized
conjugate in Section~\ref{sec:2.1} satisfies \(A^tA=I+O(R_0)\). In either dimension the
normalized form has least eigenvalue \(\gg L_0^{-50}\).
The integral linear systems for all near matrices have coefficients
\(\ll L_0^{50}\) and residuals \(O(L_0^4 R_0)\) on that form.
A row basis of the stacked equations has a nonzero pivot minor of absolute
determinant at least one and
\(O(L_0^{300})\). We round the free coordinates to multiples of
\(1/\lceil L_0^{500}\rceil\) and solve for the pivots exactly. Cofactors bound
the change by \(O(L_0^{310}(R_0+L_0^{-500}))=o(L_0^{-50})\).
Thus after clearing denominators there is an integral positive form
\(Q'\) with entries \(O(L_0^{810})\) preserved by all normalized
matrices in question. The primes dividing \(2\det Q'\) can now be
excluded at a cost of only a bounded number of primes in our interval.

For this form the number of rational isometries of denominator
dividing \(m\) supported at the remaining primes is
\(O_\varepsilon(m^{1+\varepsilon})\), uniformly in the form.
To count their image lattices, fix an odd good prime \(p\). The image lattice
is self-dual, so the elementary distances are \((-a,0,a)\) in
dimension three or \((-a,a)\) in dimension two, \(a\le v_p(m)\).
For \(a>0\) its quotient modulo the intersection with the standard
lattice is cyclic, generated by \(p^{-a}u\) for a primitive \(u\).
The intersection is given by \((u,x)_{Q'}=0\bmod p^a\) by integrality
and equality of indices. The line of \(u\bmod p^a\) determines the
lattice. Indeed two lifts after unit scaling differ by \(p^a z\)
and their norms vanish modulo \(p^{2a}\), so oddness implies
\((u,z)_{Q'}=0\bmod p^a\). The nonsingular projective quadric has
\(O(p)\) points modulo \(p\) by solving a quadratic in an affine
chart, and each lifts at most \(p\) ways per step by the nonzero
gradient. This proves the local count. Equal local lattices everywhere
give equal rational lattices by clearing denominators and primary
decomposition. The remaining integral automorphism group is finite
by positivity and has uniformly bounded order since it injects
modulo three. Indeed a prime-order element of the kernel would
contradict the binomial expansion at the first nonzero power of
three, also for order three. This proves the count. In the triangular
case the preceding direct bound suffices.

Among the remaining primes we use the more frequent amplifier type,
with unit phases matching the eigenvalues. Write \(N\)
for their number, \(\gg L_0/\log L_0\). Its eigenvalue has modulus
at least \(N/2\). Apply the amplifier to the values of \(\phi\) reproduced by \(P_g\) in \eqref{eq:6}.
Cauchy--Schwarz costs the squared norm of the corresponding sum of kernels,
since \(\|\phi\|_2=1\). Moving the adjoint to the same side is legitimate
because group convolution on the right commutes with correspondences.
Indeed the integral of the product of the two periodizations is the kernel
of the convolution operator times its adjoint. Unfolding the left cosets
against this periodization evaluates the correlation over the integral
elements of each double coset, possibly with inversion, which preserves
the spread and gaps. Divide by \(N^2/4\).

For distinct primes the first type has no near contribution, the
second costs \(O_\varepsilon((pq)^{-1+\varepsilon})\) in counts
by the denominator \(pq\) and coefficient \(1/(pq)^2\).
For equal primes \eqref{eq:9c} gives \(O_\varepsilon(p^\varepsilon)\)
including the identity. For \(E_p,E_p^*\) the denominators are at
most \(p^2\), with weight \((p+1)/p^4\). This proves the asserted
near bound since \(|K|\ll T^3\). On the far part \eqref{eq:9c} and coprime
concatenation give only a bounded number of double cosets per ordered
pair, each with bounded coefficient and \(m\ll L_0^2\). The count in
\eqref{eq:9b} already sums over all integral members of a double coset. Thus
the \(N^2\) ordered pairs are canceled by the amplifier normalization,
leaving the squared far exponent \(149/50+210\ell\).

It is therefore the near contribution that determines the saving.
Consequently the squared exponent in the entire bulk \(Y\le T^{37/50}\)
is at most \(3-\ell\), up to the arbitrary epsilon. The slightly earlier
switch to the mass estimate avoids a separate oscillatory analysis of the
amplified central coordinate.

\section{The norm of the periodized kernel}\label{sec:3}

We show, with \(J_0=1+T/Y\), that
\[
                 \|P_g\|_2^2\lesssim_\varepsilon
                T^3+T^{3/2}Y^2(J_0/B)^{1/2}  \tag{10}\label{eq:10}
\]
throughout the transition. With no Hecke correspondence left, the
central entries for fixed adjacent entries run through a full shifted
mesh. In \cite[\S5, \textup{(21)}]{WP} the central derivative is
restricted in the periodization of a single kernel. Here we apply
Poisson summation to the correlation on each large-gap shell.
This gives a normalized frequency width \(T^\xi/\sqrt{TR}\) adapted
to the displacement, without differentiating a common cutoff on all
the smaller shells.

For \(r\asymp R,\ d\le h\le R\), the matrix count from \eqref{eq:9a} with determinant one
recovers the height factors of \cite[Lemma~6]{WP} and gives
\[
        \ll (1+RB)(1+RA+Y\sqrt{Rh}+YA Rh).
\]
For \(r\le T^{-1}\) the count is bounded since \(Y\ll T\). For \(R\ge T^{-1}\) clip the gap
scale at \(h_0=\sqrt{R/T}\) and sum dyadically. By \eqref{eq:7} this costs, up to logs,
\[
     (1+RB)\{(T^2/R)(1+RA)+T^{7/4}Y R^{-1/4}+T^{3/2}YA R^{1/2}\}.
\]
For \(R\ll1/B\) this is \(O(T^3+T^{3/2}Y^2/\sqrt B)\), since \(A\ll Y\ll T\). This also
handles all bounded \(B\) after changing the fixed constant.

In the remaining range \(R\gg1/B\) the integral matrices are upper triangular by the
lower-entry test in Section~\ref{sec:2.1}. Remove diagonal signs on the left of \(b\), which
does not affect \(k(bh)\). Write
\[
          b=\begin{pmatrix}1&u&w\\0&1&v\\0&0&1\end{pmatrix}.
\]
The successive meshes are \(1/B,1/A,1/Y\) with possible shifts (here take \(A,B\) equal to
the actual heights). Interlacing both \(b^tb\) and \(bb^t\) with the leading and trailing
two-dimensional compressions, respectively, gives \(\bigl||u|-|v|\bigr|\ll h\). Indeed the
compression eigenvalues are \(\exp(\pm2\operatorname{arsinh}(|u|/2))\) and the analogous
pair for \(v\), and the same ordered one is caught between the close eigenvalues in each
case. For fixed \(u,v\), the trace test in \eqref{eq:9a} restricts \(w^2\) to intervals of
length \(O(Rh)\). Thus the count is also
\[
                  \ll (1+RB)(1+hA)(1+Y\sqrt{Rh}).
\]
Here \(Y\sqrt{Rh_0}\gg1\) because \(B\le\sqrt Y,\ Y\ge T^{37/50}\). For \(h_0\le h\ll 1/B\)
the cost divided by \(T^{3/2}Y^2\) is at most
\[
         C(R+B^{-1})\left(\sqrt h+\frac{1}{A\sqrt h}\right)
                     \ll B^{-1/2}+T^{1/4}/A\ll (J_0/B)^{1/2}.  \tag{11}\label{eq:11}
\]
For the last inequality square and use \(B^3\le Y^{3/2}\ll T^{1/2}Y\). We can include gaps
up to any fixed multiple of \(1/B\) here, since \(h_0\ll1/B\).

\subsection{Poisson summation on a fixed shell}\label{sec:3.1}

On a shell of simple eigenvalues the smaller gap controls the derivatives
of the cutoff. We use smooth dyadic cutoffs in \(R\) and in the two
adjacent gaps at scales with minimum
\(h\ge c_0/B\). The constant \(c_0\) may be taken large. A derivative of order \(j\) in
\(w\) costs \(O_j(h^{-j})\), by differentiating the simple eigenvalues (or using resolvent
circles at distance comparable to the gap). For fixed \(u,v\) apply Poisson summation on the
\(w\)-mesh to the integral in \eqref{eq:6}, with prefactor \(Y\) and phase
\[
                     \psi(h')-2\pi jYw,\qquad j\in\mathbb Z.
\]
Here \(h'\) is the compact integration variable and the shift only gives a unit factor.
Frequencies \(|j|Y>C_1T\) are rapidly negligible after summation by integration in \(w\),
since \(h^{-1}\ll\sqrt T\). For the other \(O(J_0)\) frequencies retain
\[
 |\nabla_{h'}\psi|\le T^\xi\sqrt{TR},\qquad
 |\partial_w\psi-2\pi jY|\le T^\xi\sqrt{T/R}
\]
up to fixed constants, where \(\xi>0\) can be arbitrarily small.

The order of localization is important. We first insert only the \(h'\)-gradient cutoff. The discarded integral is
negligible by integration in \(h'\) as in \eqref{eq:7}, since the shell amplitude is
independent of \(h'\). Its \(w\)-derivatives after insertion might cost \((T/R)^{1/2}\) per
derivative. At the stated width for the second cutoff, the derivative costs of the first
cutoff, the shell and the new cutoff are all \(\ll_j (T/R)^{j/2}\), since mixed derivatives
of \(\psi\) are \(O_j(T)\). Repeated integration by parts in \(w\) gains \(O(T^{-\xi})\) per
step or better. All discarded errors are smaller than any power, including polynomially many
mesh choices and the prefactors. The larger normalized width \(T^\xi/\sqrt{TR}\) is at most
\(O(T^\xi/(Bh))\), since \(h\ll R\ll1\) and \(B\ll\sqrt T\).

Write \(S=V\operatorname{diag}(z_i)V^t\) in order. The right derivative formula in \eqref{eq:8} implies
\[
 J(bh')=bJ(h')b^{-1}+O(T^\xi\sqrt{R/T}).
\]
The \(w\)-derivative divided by \(T\) is \(J(bh')_{31}\), since \(\partial_w b=E_{13}b\).
The \(31\) entry of \(bJ(h')b^{-1}\) is unchanged by triangular conjugation. Further,
\eqref{eq:8} bounds the off-diagonal entries of \(V^tJ(h')V\) by \(O(T^\xi\sqrt{R/T}/h)\).
Ordered eigenvalues change by at most the operator norm of the perturbation, so for some
permutation of \(\tau_i=t_i/T\) we must have
\[
          |(V\operatorname{diag}(\tau_{\pi(i)})V^t)_{13}
                        -2\pi j Y/T|\ll \beta,\qquad
                   \beta=T^\xi/(Bh).  \tag{12}\label{eq:12}
\]
On the retained set the absolute integral in \(h'\), including \(|b_\mu|^{-2}\), is bounded by
\(O(T^{3\xi} T^{3/2}R^{-1/2}/h)\) by \eqref{eq:9} at the enlarged gradient threshold.

Thicken the \(u,v\) choices into disjoint cells of sides \(c/B,c/A\) with small fixed \(c\),
keeping \(w\) continuous. Eigenvalues change by \(O(c/B)\), preserving the gap scales, and
the frames change up to signs by \(O(c/(Bh))\) by expanding the perturbed eigenvectors in
the old basis. Thus \eqref{eq:12} persists with a larger constant. The prefactor and the
inverse cell area together are \(O(Y^2)\). We will use this Poisson estimate only when the
enlarged windows are disjoint for each permutation.

\subsection{Volumes of sets of singular frames}\label{sec:3.2}

For any center the set of rotation frames in \eqref{eq:12} for one permutation has Haar
measure \(m\lesssim_\varepsilon\beta\). Indeed the function is \(F(V)=\operatorname{tr}(E
V\Lambda V^t)\) with \(E=(E_{13}+E_{31})/2\) of simple spectrum and \(\Lambda\) the permuted
diagonal. If \(|\nabla F|\le q\), the commutator with \(E\) is \(O(q)\), by differentiation
in rotations. The column corresponding to the isolated spectral eigenvalue is within
\(O(q)\) of an eigenline of \(E\) by diagonal approximation, costing \(O(q^2)\) in area.
Derivatives are bounded uniformly. For \(|\omega|\ge1\), cutting at gradient
\(|\omega|^{-1/2}\) and integrating by parts three times on each larger dyadic shell bounds
the Fourier integral of \(e^{i\omega F}\) by \(O(|\omega|^{-1})\), since the shell cost is
\(O(q^2(|\omega|q^2)^{-3})\). Majorizing an interval by a scaled smooth bump gives
\(O(\beta\log(2/\beta))\) for \(\beta\le1\). The bound for larger \(\beta\) is immediate.

To convert this one-frequency bound into a volume estimate, we use
\cite[Lemma~8]{WP}. For a Haar-measurable set of frames invariant
under eigenvector signs and of measure \(m\), its inverse image in
\(u,v,w\) on the shell has volume
\[
                              \ll R h^{3/2}\sqrt m.  \tag{13}\label{eq:13}
\]
We prove this by separating a neighbourhood of the singular locus
of the map to the right singular frame. Write
\(b=U\operatorname{diag}(\sqrt{z_i})V^t\), put \(C=(U_{ij}^2)\) and
\[
  P=\det[{\mathbf{1}},\operatorname{diag}(bb^t),\operatorname{diag}((bb^t)^{-1})].
\]
The absolute Jacobian for the map to \(V\) is comparable to
\(|\det C|/(R^2h)\asymp |P|/(R^4h^2)\). For the second comparison multiply \(C\) by the
matrix with rows \((1,z_i,z_i^{-1})\).

For the first, on positive determinant-one symmetric matrices \(S\) near \(I\), use the
three upper entries of the Cholesky factor together with \(p=\log
S_{11},q=\log(S^{-1})_{33}\) as coordinates. The density is smooth positive in these
variables. The slice \(p=q=0\) fixes the three Cholesky diagonal entries at one. In
eigen-coordinates the density is comparable to \(R^2 h\) by the three eigenvalue differences
in the rotation directions. In detail a skew variation in the plane of eigenvectors \(i,j\)
multiplies its symmetric off-diagonal entry by \(z_i-z_j\), and the two diagonal coordinates
stay in a compact regular chart of the positive diagonal group. At fixed \(V\), the two
differentials on the slice are \(\sum U_{1i}^2 d\log z_i,-\sum U_{3i}^2d\log z_i\), because
\(U_{1i}=\sqrt{z_i}V_{1i}\), \(U_{3i}=V_{3i}/\sqrt{z_i}\). With \(\sum d\log z_i=0\) the
absolute two-dimensional determinant is \(|\det C|\). Taking the ratio of the full Jacobians
gives the assertion.

At nonsingular points the multiplicity is bounded. For fixed \(V\) the eigenvalues solve
\[
 \sum V_{1i}^2z_i=1,\quad \sum V_{3i}^2\prod_{j\ne i}z_j=1,\quad
 z_1z_2z_3=1.
\]
On the first plane there are at most six transverse intersections of the conic and cubic.
For linear components restrict to the lines, discarding shared components since they are not
transverse. For a nonsingular conic use lines through a point of it to parametrize the
second intersection by homogeneous quadratics, giving a binary form of degree six or an
identically vanishing restriction. Cholesky is unique. Thus one may change variables on
injective patches with bounded total multiplicity.

Direct expansion gives
\[
 P=u^4-u^2v^2+v^4-w^4+(2uvw-u^2v^2)(u^2+w^2-v^2).
\]
Here \(\max(|u|,|v|,|w|)\asymp R\). On \(|P|\le\alpha R^4\) for small \(\alpha\), one must
have \(|w|\gg R\) by \(u^4-u^2v^2+v^4\ge(u^4+v^4)/2\). There \(|P_w|\gg R^3\) with fixed
sign on each side of zero, taking the support sufficiently small. The \(w\)-length is
\(O(\alpha R)\), also true for larger \(\alpha\) by volume. Using \(\bigl||u|-|v|\bigr|\ll
h\) gives volume \(O(\alpha R^2h)\). On the complement the Jacobian gives
\(O(h^2m/\alpha)\). For \(m=0\) let \(\alpha\) tend to zero.
Otherwise balance at \(\alpha=\sqrt{hm}/R\) when this is at most one.
If it exceeds one, the restriction on the two absolute values and
the bounds on the three entries give volume
\(\ll R^2h\le Rh^{3/2}\sqrt m\) directly. This proves \eqref{eq:13}.

\subsection{Summing the shells}\label{sec:3.3}

One can combine the frequency conditions before using \eqref{eq:13} if their enlarged
intervals are disjoint. In general, when \(J_0\beta\gtrsim1\), use the original sum without
Poisson summation and thicken all three coordinates. Its volume bound from \eqref{eq:13}
uses \(m=1\), valid since \(h\gg 1/B\). When \(J_0\beta\) is smaller than a sufficiently
small absolute constant, the enlarged intervals are disjoint per permutation and the union
has measure \(\lesssim_\varepsilon J_0\beta\). Thus in either case the shell costs at most
\[
 \lesssim_\varepsilon T^{3/2+3\xi}Y^2(Rh)^{1/2}(J_0\beta)^{1/2}
       \ll T^{3/2+4\xi}Y^2(J_0/B)^{1/2}.
\]
Together with \eqref{eq:11} and the small displacements this proves \eqref{eq:10}, taking
\(\xi\) arbitrarily small. The choice of whether to apply Poisson depends only on the shell
scales.

\section{The transition range}\label{sec:4}

We can now multiply the mass bound \eqref{eq:2} by the kernel bound
\eqref{eq:10} in \eqref{eq:6}. Writing \(w=\log_T Y,\ b=\log_T B,\ s=\log_T Z=2w-b-1\), we have \(37/50\le w\le1,\ 0\le
b\le w/2\) up to fixed factors. In \eqref{eq:6} the diagonal term from \eqref{eq:10} has
squared exponent \(3-11s/20\), with \(s\ge11/100\). The other term has exponent
\[
        3/2+2w+(1-w-b)/2-11s/20
                         =5/2+w/2-s/20\le 3-1/40 ,
\]
using \(s\ge3w/2-1\). This proves the transition bound and, together with
Section~\ref{sec:2.2}, gives the claimed bound through \(Y=CT\). It covers the full
nonabelian transition, independently of the estimate for the first Whittaker coefficient.

\subsection{Larger height products}\label{sec:4.1}

The estimate extends to higher products. Suppose \(C_*T\le Y\le T^{7/6}\), where \(C_*\) is
fixed and sufficiently large. By \eqref{eq:0.12} we may take \(A\ll T\). Use \(w,b\) as
above, \(a=w-b\), \(B_0=\min(B,\sqrt T)\). Only the gap cutoff will use the capped height. The lattice spacings still use the actual heights. We claim
\[
 |\phi(g)|^2\lesssim_\varepsilon
 \big(T^2Y+T^{3/2}Y^2 B_0^{-1/2}\big)
 \min\{Y^{-1/2},(A^2 Y^3)^{-1/9}\}.  \tag{14}\label{eq:14}
\]
Here the second mass bound is useful when one height is much larger than the other.

Let \(c_{\mathrm{box}}>0\) bound from below the ratio of the product on
the fixed enlargement in \eqref{eq:6} to the product at the center.
The tail threshold is \(C_2\) times \(T\). We choose \(C_*\) so that
\(c_{\mathrm{box}}C_*>C_2\) and take \(C\ge C_*\) in the preceding transition
estimate. Thus even at \(Y=C_*T\) only the abelian rows remain on the
enlargement up to rapid decay. Parseval on the full unipotent cube gives
the first mass bound by \eqref{eq:1}. For the second, repeat
\eqref{eq:4}--\eqref{eq:5} on the original height box with \(u\asymp A,\ v\asymp B\), using
\(P=(A^2Y^3)^{1/9}\). Here \(P\ll A T^{-c}\) for some fixed \(c>0\), since \(b\le w/2\).
Also \(Y/P\) grows by a power. The bad fraction is
\[
      \ll P^3/Y^2+P^3/(AY)\ll A^{-1/3}.
\]
The first term of the resulting mass inequality costs \(P^{-1}\) up to logs, and
\(A^{-1/3}(P/Y)^{1/2}=P^{-1}\). The term with the square of the bad fraction is absorbed as
before. This proves the asserted mass factor.

For the kernel use \(1/B_0\) throughout in place of the cutoff \(1/B\), retaining the actual
meshes throughout. Below \(r=1/T\) there are \(O(1+Y/T)\) matrices by \eqref{eq:9a}, since
\(A\ll T\). For \(1/T\le R\ll1/B_0\) the first term of the basic shell estimate in
Section~\ref{sec:3} is \(O(T^2Y)\) after expansion. The second is also \(O(T^2Y)\) because
\(R^{-1/4}\ll T^{1/4}\) and \(B R^{3/4}\ll T^{1/4}\) using \(B\le T^{7/12}\). The last term
is \(O(T^{3/2}Y^2 B_0^{-1/2})\), since after dividing by \(T^{3/2}Y^2\) it is
\(R^{1/2}/B+R^{3/2}\). Above this cutoff, \eqref{eq:11} with \(h\ll1/B_0\) costs
\(O(B_0^{-1/2}+T^{1/4}/A)=O(B_0^{-1/2})\), as \(A\ge\sqrt T\). For the remaining gaps the
proof of \eqref{eq:12}--\eqref{eq:13} applies with \(\beta=T^\xi/(B_0 h)\). The actual cell
diameters are \(O(1/B_0)\), their inverse areas remain \(O(Y)\), and \(J_0\ll1\). These
estimates prove \eqref{eq:14}.

The first term in \eqref{eq:14} costs at most \(2+w/2\) in the squared exponent. For
\(b\le1/2\), use the second mass bound on the other term to obtain
\[
  3/2+13w/9-5b/18\le 16/9+7w/6,
\]
since \(b\ge w-1\) up to constants. For \(b\ge1/2\) the first mass bound gives \(5/4+3w/2\).
Consequently the squared exponent is at most \(3-1/396\) throughout \(C_* T\le Y\le
T^{23/22}\). This also gives a strict saving when \(B\ge\sqrt T\) and \(Y\le T^{7/6-\eta}\)
for every fixed \(\eta>0\), together with the lower ranges. In particular the stated saving
holds on the full range \(Y\le T^{23/22}\).

\section{The abelian expansion in the deep cusp}\label{sec:5}

Beyond the range just treated, \(Y>T^{23/22}\), the first Whittaker
argument alone rules out every row with \(c\ne0\) in \eqref{eq:0.4},
since for sufficiently large \(T\)
\[
 m y_1r\ge m |c|Y>C_2 T .
\]
By \eqref{eq:0.12} the sum of all such terms is rapidly decreasing, uniformly even at
unbounded height. The two rows \((0,\pm1)\) have \(r=1,\ x'=x_2\bmod 1\). Consequently, for
each \(J\),
\[
 \phi(g)=
 \sum_{\substack{mn\ne0\\ |m|y_1,\,|n|y_2\le C_2 T}}
 \frac{\mathcal{A}(|m|,|n|)}{|mn|}\,
 W(|m|y_1,|n|y_2)e(mx_1+nx_2)+O_J(T^{-J}).  \tag{15}\label{eq:15}
\]
Each surviving positive pair contributes all four sign choices in
\eqref{eq:15}, from the two primitive rows and the two signs of the
second index. The sum is empty if either height exceeds \(C_2T\). In particular a height \(O(1)\) in this
range forces rapid decay, on either side. In the nonempty case both heights exceed
\(T^{1/22}/C_2\). On dyadic rectangles \(|m|\asymp M_1, |n|\asymp M_2\) put \(X=M_1M_2\).
Then \(X\ll T^2/Y<T^{21/22}\) up to a fixed factor. Cauchy--Schwarz costs at most
\[
  \sup|W|\left(\frac{1}{X}\sum_{\mathrm{rectangle}}|\mathcal{A}|^2\right)^{1/2}
  \tag{16}\label{eq:16}
\]
up to an absolute constant. All rectangles used here can be clipped at the two individual
cutoffs. To spell out the range, take \(a=\log_T y_1,\ b=\log_T y_2,\ m_0=\log_T M_1,\ n_0=\log_T M_2\), ignoring constant factors. In the order \(a\ge b\) it is
\[
   1/22\le b\le a\le1,\quad a+b\ge23/22,\quad
   0\le m_0\le1-a,\quad 0\le n_0\le1-b .
\]
Thus a pair of intermediate heights, a bounded \(m\)-sum with a longer \(n\)-sum, and two
bounded sums are covered by the same estimate. The opposite height order interchanges the
intervals. In particular both the face \(m_0=0\) and the face \(n_0=0\) are included.

\paragraph{Coalescing ordinates and complementary series.} If \(D=O(1)\), use Mellin
inversion in \eqref{eq:0.3} at both real parts one. The power of \(uv\) cancels. By the same
Stirling calculation as \eqref{eq:0.7}, valid here since the gamma arguments have real part
at least \(1/2\), the majorant is \(\langle r-z\rangle^{-1/2}\) times the exponential of
minus a fixed multiple of the bracket in \eqref{eq:0.7}. One integration interval has length
\(O(1)\), the other \(O(T)\), allowing unit enlargements and summable exponential tails.
This costs \(O(T^{1/2})\). By \eqref{eq:0.10}, with spectral product \(TD\asymp T\), the
second factor of \eqref{eq:16} is \(\lesssim_\varepsilon T^{3/4}X^{-1/4}\). This gives
\(T^{5/4+\varepsilon}\) in the norm, including every nonimaginary case. The following
argument for imaginary parameters also applies to all gaps growing arbitrarily slowly.

\paragraph{Imaginary parameters.} For \(\Re\mu=0\), let \(\pi\) be the associated unitary
cuspidal representation on \(\mathrm{GL}_3/\mathbb Q\), with trivial central character. Here
one uses the full-level adelization, with the scalar direction trivial and negative
determinant accounted for by the scalar \(-I\) in odd rank. Equivalently strong
approximation identifies this quotient with the spherical level-one quotient for
\(\mathrm{PGL}_3\). Strong multiplicity one for cuspidal representations
\cite[II, Theorem~4.4]{JS} identifies the representation for a
joint eigenvector. Interchanging the two indices can replace \(\pi\) by its dual, harmless
throughout.

The coefficient \(\mathcal{A}(1,1)\) is nonzero by \eqref{eq:0.9} and induction. Write
\(\lambda(m,n)=\mathcal{A}(m,n)/\mathcal{A}(1,1)\) for positive indices. With \emph{finite}
\(L\)-functions we have
\[
 |\mathcal{A}(1,1)|\asymp L(1,\pi,\mathrm{Ad})^{-1/2},\qquad
 L(s,\pi,\mathrm{Ad})=L(s,\pi\times\widetilde\pi)/\zeta(s).
  \tag{17}\label{eq:17}
\]
We derive \eqref{eq:17} by residues to make the uniformity at merging
ordinates explicit. Put
\[
 E(g,w)=\sum_{\mathbf a\ {\mathrm{primitive}}}\|\mathbf a g\|^{-3w},
 \qquad J(w)=\int |f(u,v)|^2 (u^2v)^w\,d^*u\,d^*v .
\]
For real \(w>1\) the unfolding of \S\ref{sec:0}, now retaining the full weight, gives for a
fixed positive measure constant \(c\)
\[
  \int_{\Gamma\backslash G}|\phi|^2 E(g,w)\,dg
   =c J(w)|\mathcal{A}(1,1)|^2
           \sum_{m,n\ge1}\frac{|\lambda(m,n)|^2}{(m^2 n)^w}
   =c J(w)|\mathcal{A}(1,1)|^2
              \frac{L(w,\pi\times\widetilde\pi)}{\zeta(3w)}.  \tag{17a}\label{eq:17a}
\]
Indeed the first equality divides out \(Y^2\) in Parseval and rescales \(y_1,y_2\) by
\(m,n\). For the second, the two prime recursions \eqref{eq:0.9} are the two Pieri rules for
the three-variable Schur polynomials at determinant-one Satake parameters. The normalized
value at \(p^i,p^j\) is the Schur character of partition \((i+j,j,0)\) or its dual, by the
same triangular uniqueness used after \eqref{eq:0.10}. Their absolute values agree by
unitarity. In the Schur Cauchy identity for the diagonal product, write the partitions as
\((i+j+k,i+k,k)\). Their sizes are \(2i+j+3k\), and the determinant power \(k\) has no
effect on the squared character. Summing over \(k\) gives exactly \(\zeta(3w)\). This proves
the Euler calculation first far to the right and then for \(w>1\) by nonnegative
convergence.

For a fixed determinant-one lattice the number of vectors of norm at most \(R\) is
\((4\pi/3)R^3+O_g(R^2+1)\) by bounding the boundary layer with a fundamental parallelepiped.
Removing the zero vector, partial summation and division by \(\zeta(3w)\) give
\((w-1)E(g,w)\to 4\pi/(3\zeta(3))\).
Pass through the integral for the fixed form using rapid decay on the Siegel set and the
bound by \(\|g^{-1}\|^{3w} E(1,w)\). The left residue is therefore a positive constant
independent of the form.

To check \(J(1)\asymp1\), apply Plancherel to \eqref{eq:0.3} at \(s=w+ir,t=w/2-iz\). The
limit \(w\downarrow1\) is allowed by exponential tails for the fixed parameters, or by
Mellin inversion on these positive lines. At one the squared majorant and minorant are
constant multiples of
\[
  \big(\langle r-z\rangle \textstyle\prod_j\langle z-t_j\rangle\big)^{-1/2}
\]
times the exponential in \eqref{eq:0.7}. We may work on the two unit-enlarged rectangles in
\eqref{eq:0.7}, absorbing the tails as there. If \(r\) runs on the long interval and \(z\)
on the short, integration in \(r\) costs \(O(\sqrt T)\). The distant endpoint for \(z\)
contributes \(O(T^{-1/2})\), and the inverse square roots of the two bracketed distances to
the short endpoints have integral \(O(1)\) by the beta integral. The middle thirds give the
matching lower bound, using a unit interval for a gap smaller than one. On the reversed
rectangle let \(x\) be the distance of \(z\) from the middle ordinate on the long interval
of length \(L_1\). Integration in \(r\) costs \(O(D/\sqrt{D+x})\), leaving at most
\[
    C\int_0^{L_1}\frac{D}{D+x}\,
     \frac{dx}{\sqrt{\langle x\rangle\langle L_1-x\rangle}}+O(1)\ll1 .
\]
Unit enlargements only change constants. This proves \eqref{eq:17} by residues. Plancherel
at the limiting lines also follows directly by shifting the inverse Mellin contours in
\eqref{eq:0.3}, since the parameters are imaginary and the integrand has exponential decay
away from the two bounded rectangles for each fixed spectrum.

For comparison with the arithmetic normalization in the literature,
see Blomer--Harcos--Maga~\cite[before Theorem~1 and equations
\textup{(9), (12), (14)--(16)}]{BHM}. In their notation \(3\nu_0=\mu_1-\mu_3,\ \nu_1-\nu_2=\mu_2\). Their Bessel integral has the same powers and orders as
\eqref{eq:0.11}. Its multiplier has modulus
\(4\pi^{3/2}\prod_{j=0}^2|\Gamma(1/2+3\nu_j/2)|^{-1}\asymp16e^{\pi(t_1-t_3)/2}\) by the
hyperbolic cosine formula for the gamma modulus.

When only the first pair survives, \eqref{eq:17} explains why the
mean square of the Hecke eigenvalues alone cannot suffice. The bound
we prove in \S\S\ref{sec:6}--\ref{sec:10} is
\[
                       L(1,\pi,\mathrm{Ad})\gg_\varepsilon T^{-\varepsilon}.
  \tag{18}\label{eq:18}
\]
We also need the following estimate for the arithmetically normalized
coefficients. It is the one-index specialization of
\cite[equation~\textup{(20)}]{BHM}, and we recall the proof.
\[
 \sum_{r\ge1} (|\lambda(r,1)|^2+|\lambda(1,r)|^2)r^{-1-\varepsilon}
       \ll_\varepsilon T^\varepsilon.
\]
Indeed take \(m=1\) in the nonnegative sum in \eqref{eq:17a}, use
\(|\lambda(1,r)|=|\lambda(r,1)|\), and apply the upper bound on the line \(1+\varepsilon\)
in \S\ref{sec:10.3} to the diagonal product over \(\mathbb Q\). That upper bound uses only
Rankin--Selberg theory for \(\pi\), so it applies in the self-dual case as well. To see
precisely why this covers short boxes use
\[
 \lambda(m,n)=\sum_{l\mid(m,n)}\mu_{\mathrm{Mob}}(l)\lambda(m/l,1)\lambda(1,n/l).
\]
The subtraction in the local numerator comes from coupling the two
Hecke recursions. In fact \eqref{eq:0.9} and its transpose give the two local series for \(a_i=\lambda(p^i,1),
b_j=\lambda(1,p^j)\) with numerators one and denominators \(1-\alpha_p x+\bar\alpha_p
x^2-x^3\) and its conjugate. Indeed the transposed relation gives \(\lambda(p^{i-1},p)=\bar\alpha_p a_{i-1}-a_{i-2}\), taking
negative indices as zero. The products over primes of \(a_i b_j-a_{i-1}b_{j-1}\) obey both
recursions by substitution and agree at the origin, proving the identity by triangularity.
By divisor bounds and Cauchy--Schwarz,
\[
    \sum_{\mathrm{rectangle}}|\lambda(m,n)|^2
          \lesssim_\varepsilon\sum_{l\le 2\min(M_1,M_2)}
                     (M_1/l)(M_2/l)\ll X.  \tag{19}\label{eq:19}
\]
Thus \eqref{eq:17}--\eqref{eq:19} remove all power loss in the second factor of
\eqref{eq:16}, even at \(X=1\). No estimate in a short interval far from the origin is being
used.

There is a quick bound sufficient for the theorem. In \eqref{eq:0.11} let
\(s=\ell/(1+\ell)\) and denote the arguments of \(\mathcal{K}\) by \(U,V\), in order. Then
\[
 (2\pi)^2uv=UV\sqrt{s(1-s)},\quad
 2d\log U=s\,d\log\ell,\qquad 2d\log V=-(1-s)d\log\ell.
\]
Cauchy--Schwarz bounds \(|W|\) by a constant times
\[
  \int_0^\infty x e^{\pi M}|K_{iM}(x)|^2dx
   =e^{\pi M}\frac{\pi M}{2\sinh(\pi M)}\ll T
\]
by the classical Mellin product integral \cite[6.576.4]{GR}. This already gives
\(T^{1+\varepsilon}\) in \eqref{eq:15}. For the sharper row of the table we give the
oscillatory argument as well.

\subsection{A uniform Whittaker estimate}\label{sec:5.1}

The sharper entry in the last row uses the imaginary-parameter part
of Peng and Wu \cite[\S9, \textup{(26)}]{PW}. With the normalization
of \eqref{eq:0.11} the estimate is
\[
             |W(u,v)|\lesssim_\varepsilon T^{3/4}
       \quad (\Re\mu=0,\ u,v\gg1).  \tag{19a}\label{eq:19a}
\]
The estimate is uniform as the ordinates coalesce. We separate the
turning regions of the two Bessel functions from the portion where both
oscillate. In the latter region the relative signs of the two phases
determine which derivative has a lower bound.
For \(F(x)=\mathcal{K}(M e^x)\), \(P=e^{2x}\), in
\(P\ge1-M^{-2/3}\) the supremum and total variation on a dyadic
piece of \(J=1+M^{2/3}(P-1)_+\) are
\(O_N(M^{-1/3} J^{-N})\). Indeed shift the integral to imaginary
part \(\pi/2-M^{-1/3}\). For \(P\le4\) the modulus is bounded
by \(C\exp(-c M^{2/3}[(P-1)_++(\Re x')^2])\) in the shifted
variable \(x'\). One log derivative costs at most
\(C M e^{|\Re x'|}(M^{-1/3}+|\Re x'|)\) under the integral.
The derivative is therefore \(O(M^{1/3}e^{-c'(J-1)})\), giving
the claimed variation by the interval length. Above \(P=4\)
a fixed shift to \(\pi/2-1/2\) gives exponential decay.

For \(X=\sqrt{1-P}\ge M^{-1/3}\), the decomposition is a sum
of two terms
\[
 M^{-1/2} X^{-1/2} b_\pm(x)e^{\pm i M S(x)},\qquad S'=X ,
\]
with bounded supremum and variation of \(b_\pm\). For a derivation,
the Bessel equation follows by differentiating under the integral
and integrating by parts, giving \(F''+M^2X^2 F=0\). Set \(U=X^{1/2}F\).
In the variable \(S\) its equation is
\(U_{SS}+M^2U=V U\), \(V=X''/(2X^3)-3(X')^2/(4X^4)\).
At \(X=M^{-1/3}\) we have \(|U|+|U_S|/M\ll M^{-1/2}\)
by the shifted contour. From \(X'=-P/X\) one gets
\(\int |V|dS/M\ll M^{-1}\int_{M^{-1/3}}^1 X^{-4}dX\ll1\).
Variation of constants for
\(b_\pm=M^{1/2}e^{\mp iMS}(U\pm U_S/(iM))/2\)
now gives the assertion, since the sum of the absolute derivatives
is bounded by \((|V|/M)(|b_+|+|b_-|)\).

Put \(p=(2\pi u/M)^2,q=(2\pi v/M)^2\),
\(s=\ell/(1+\ell), h=s(1-s), P=p/(1-s), Q=q/s\).
The measure is \(ds/h\). We may retain \(P,Q\le4\) by exponential
decay and \(u,v\gg1\). This also leaves \(s,1-s\gg T^{-2}\).
To separate the two turning regions from the range of simultaneous
oscillation, we partition dyadically in \(s,1-s\), the oscillatory
square roots \(X=\sqrt{1-P},Z=\sqrt{1-Q}\) or the corresponding
transition variables \(J\). Only logarithmically many factors
are lost. When both oscillate the amplitude after dividing \eqref{eq:0.11}
by \(M\) has supremum plus variation \(\ll\sqrt{pq/(XZ)}\).
The phase derivative in \(s\) is \(M F_0/(2h)\), where
\[
 F_0=\text{constant}\ \pm A\ \pm C,\qquad A=sX,\quad C=(1-s)Z.
\]
For \(|F_0^{(j)}|\ge K_0>0,\ j=2,3\), the oscillatory integral
against \(ds/h\) gains \((M h^j K_0)^{-1/(j+1)}\) on such a piece.
Indeed the sublevel \(|F_0|\le b\) has length
\(O((b/K_0)^{1/j})\) in \(ds\) by divided differences.
On its complement partition at zeros of \(F_0'\) and the level
crossings and apply the first derivative test in \(\log\ell\),
costing \(O(1/(Mb))\). Balancing gives the claim.

Direct differentiation gives
\[
       -A''\gg \frac{sP}{(1-s)^2X^3},\qquad
       -A'''\gg \frac{sP}{(1-s)^3X^5}.
\]
Indeed \(-X'=P/(2(1-s)X)\),
\(-X''=(P/X+P^2/(4X^3))/(1-s)^2\) and
\(-X'''=(3P/X+3P^2/(2X^3)+3P^3/(8X^5))/(1-s)^3\).
Reflect to get \(C''<0,C'''>0\).
For equal signs take the geometric mean of the second derivative
bounds. For opposite signs use the third derivatives. This gives
respectively
\[
 h^2|F_0''|\gg h^{3/2}\sqrt{PQ}(XZ)^{-3/2}\ge(pq/(XZ))^{3/2},
 \qquad
 h^3|F_0'''|\gg h^2\sqrt{PQ}(XZ)^{-5/2}\ge(pq/(XZ))^2.
\]
Thus even with the amplitude the bound after division by \(M\)
is \(O(M^{-1/4})\).

If the first factor is in transition its interval has length
\(O(J M^{-2/3}/s)\) in \(ds/h\), by differentiation. For two
transitions use the larger of \(s,1-s\) for this length, giving
\(O(M^{-1/3})\) after division by \(M\). For just the first in
transition the length gives \(O(M^{-1/2}s^{-1/2}Z^{-1/2})\)
using \(\sqrt{pq}\ll\sqrt s\) and absorbing powers of \(J\).
For \(s\ge1/2\) this suffices. Otherwise \(h^2|C''|\gg Q/Z^3\).
The second derivative sublevel bound on this phase alone gives
\[
 \ll M^{1/6}\sqrt{sQ}\, Z^{-1/2}(M Q/Z^3)^{-1/3}
 \ll M^{-1/6}\sqrt s\, Z^{1/2}.
\]
The geometric mean with the length estimate is \(O(M^{-1/3})\).
Reflection covers the other transition. Restoring \(M\) proves \eqref{eq:19a}.
With \eqref{eq:17} and \eqref{eq:18} this gives the squared exponent
\(3/2\) in \eqref{eq:16}, including the rectangle \(X=1\).

\section{Base change to the Gaussian field}\label{sec:6}

Section~\ref{sec:5} needs Theorem~\ref{thm:adj} only for imaginary
parameters. The arithmetic argument applies to the whole spherical
family, including complementary series.

We first explain the implication of Barez's preprint
\cite[Theorem~1, Proposition~5.1]{Ba}. In the diagonal pair
\((\pi,\widetilde\pi)\) a character removed in his quotient is a
self-twist. Its cube is trivial by determinants and it is unramified
at every finite place, since the twist must preserve trivial inertia.
It is trivial at infinity as it has order dividing three. The class
number of \(\mathbb Q\) is one. Thus the only factor
removed is \(\zeta(s)\), also in the self-dual case. Proposition~5.1
rules out real zeros near one for the noncharacter part in the twist
case. For the disk below we use the complex region of Theorem~1. Neither temperedness nor
algebraicity is required.

Indeed the finite conductor is one and the archimedean shifts are
\(O(T)\), so the analytic conductor is polynomially bounded in \(2T\).
Write \(H_0(s)=(s-1)L_{\mathbb Q}(s,\pi\times\widetilde\pi)\), using
finite factors. For \(r=c/\log(2T)\) with \(c>0\) sufficiently small,
Barez's region and the nonvanishing of \((s-1)\zeta(s)\) near one
give a holomorphic nonvanishing \(H_0\) on \(|s-1|\le r\).
The diagonal estimate and strip interpolation in Section~\ref{sec:10.3},
with a fixed strip width and the pole removed, give
\(|H_0|\le M=(2T)^{C}\) there. Put \(h=r/\log(2T)\) for large \(T\).
Positivity of the diagonal Euler logarithm gives \(H_0(1+h)\ge h\).
Harnack's inequality for the positive harmonic function
\(\log(M/|H_0|)\) yields
\(\log(M/|H_0(1)|)\le \frac{r+h}{r-h}\log(M/h)\).
Since \(h/r=1/\log(2T)\), the right side is \(\log(M/h)+O(1)\).
Thus \(H_0(1)\gg(\log(2T))^{-2}\). The residue is positive by the
simple pole and equals the finite adjoint value since \(\zeta\) has
residue one. This proves the claimed implication.

We now give a proof independent of that zero-free region.

\paragraph{The self-dual case.}
By Ramakrishnan~\cite[Theorem~A]{Ra}, a self-dual \(\pi\) is a quadratic
twist of \(\mathrm{Ad}(\tau)\) with \(\tau\) cuspidal on \(\mathrm{GL}_2\)
and unramified at every finite prime. The determinant kills the quadratic
twist. A norm twist of \(\tau\) makes its central character trivial, since
an idele class character unramified at every finite place of \(\mathbb Q\)
is a norm power. At infinity the adjoint parameter is trivial on the unit circle
and on the sign part. Hence the two inducing characters have the same
parity and the form has weight zero. Cuspidality excludes a dihedral \(\tau\) by
Gelbart--Jacquet~\cite[\S3.7 and Remark~9.9]{GJ}. Thus \(\pi=\mathrm{Sym}^2(g)\) for a level-one
Hecke--Maass form \(g\), even or odd. Ramakrishnan--Wang
\cite[Corollary~C, \textup{(6.29)--(6.31)}]{RW} give
\(L(1,\pi,\mathrm{Ad})\gg 1/\log(2+\lambda_g)\), which implies \eqref{eq:18}
since \(1+\lambda_g\ll T^2\). See also \cite[remarks after Theorem~3]{BHM}.

\paragraph{The non-self-dual case.}
Assume henceforth that \(\pi\not\simeq\widetilde\pi\).

Write \(F=\mathbb Q(i)\), \(\chi=\chi_{F/\mathbb Q}\) and \(\rho=\mathrm{BC}_F\pi\). By
cyclic base change \cite[Chapter~III, Theorem~4.2(a)]{AC},
\(\rho\) is cuspidal. A quadratic self-twist of a
degree-three representation is impossible by determinants. By the fibre
description in \cite[Chapter~III, Theorem~4.2(d)]{AC},
\(\widetilde\rho\simeq\rho\) would give \(\widetilde\pi\simeq\pi\) or \(\pi\chi\), both
impossible. Its determinant is one.

By strong lifting \cite[Chapter~III, Theorem~5.1]{AC}, the restriction of each unramified parameter is unramified, even above 2. The complex
parameter is spherical with characters \(|\,\cdot\,|_{\mathbb C}^{\mu_j}\), using the
squared complex modulus. The two relations \(\rho\simeq\rho\xi\) and
\(\widetilde\rho\simeq\rho\xi\) each force \(\xi^3=1\) and \(\xi\) unramified everywhere
finite, since a ramified scalar twist of an unramified Weil parameter is ramified. Such a
character is trivial by connectedness at infinity and class number one. Thus the only
self-twist is the identity and \(\rho\) is not essentially self-dual.

To motivate the construction, positivity alone gives
\[
 \zeta(1+h)L(1+h,\pi,\mathrm{Ad})=L(1+h,\pi\times\widetilde\pi)\ge1 .
\]
The resulting lower bound of order \(h\) is too small to dominate a derivative error of size
\(hT^\varepsilon\). Section~\ref{sec:10} constructs a different positive product whose known
poles have total order at most \(63\) and whose desired standard factor occurs \(64\) times.
The exponent \(63/64<1\) then lets us pass from \(1+h\) to one. This requires the following
transfer.

\begin{transfer}
There is a unitary isobaric sum \(\Sigma\) of degree eight over \(F\), spherical at all places, with parameter
\[
           c(\Sigma_v)=\mathrm{Ad}(c(\rho_v))  \tag{20}\label{eq:20}
\]
at every finite place and with the six differences \(\mu_j-\mu_k,\ j\ne k\), and two zeros
as spherical exponents at infinity. Here \(\mathrm{Ad}\) acts on trace-zero matrices. An
isobaric sum records the unitary cuspidal constituents with their multiplicities.
\end{transfer}

This lemma follows from Chao and Dai
\cite[Theorems~1.3--1.4]{CD} applied to \(\rho\). Their Remark~9.2
describes the spherical argument over the Gaussian field with one
auxiliary place. We give that argument in detail, keeping track of the
place above 2 and of the full complex parameter. Weak transfer in
\cite[Definition~3.1 and Corollary~3.11]{GST} matches the infinitesimal
character and almost all finite classes. Here we need the spherical
parameter at every place. See also \cite[Theorem~A(2)]{Ta} for full
local compatibility.

Two preliminary observations simplify the proof. A \emph{weak list} is a list of unitary
cuspidal representations with real norm shifts allowed, giving \eqref{eq:20} away from
finitely many places. Imaginary shifts are absorbed into the unitary representations.

\begin{enumerate}
\item \emph{All real shifts vanish.} For an unramified unitary cuspidal representation with
matrix \(g_v\), the logarithm of the diagonal Rankin--Selberg Euler product has coefficients
\(|\operatorname{tr}g_v^k|^2/k\) at \(q_v^k\), where \(q_v\) is the residue cardinality. It
converges for real \(\sigma>1\) by positivity and the simple-pole theorem (or Landau's
theorem applied to the Dirichlet series). For \(\rho\), infinitely many \(v\) have
\(|\operatorname{tr}g_v|\le2\). Otherwise just the \(k=1\) terms give at least
\(4\log(1/(\sigma-1))+O(1)\), contradicting the simple pole. As \(\det g_v=1\) and
\(\operatorname{tr}g_v^{-1}=\overline{\operatorname{tr}g_v}\), the characteristic polynomial
and its reciprocal have bounded coefficients along those places. All adjoint eigenvalues are
bounded above and away from zero. The determinant modulus \(q_v^{-n u}\) of any shifted
block of degree \(n\) therefore forces \(u=0\).
\item \emph{A weak list cannot contain a character.} If \(\xi\) is such a character, compare
outside a finite set \(S\)
\[
 L^S(s,\rho\times(\widetilde\rho\otimes\bar\xi))
       = L^S(s,\bar\xi)\prod_{\tau\ \mathrm{in\ list}} L^S(s,\tau\otimes\bar\xi).
  \tag{21}\label{eq:21}
\]
For \(\xi=1\) this would give a pole of order at least two on the right. Otherwise the pole
on the right forces a nontrivial self-twist. We use the nonvanishing theorem
of Jacquet and Shalika \cite[II, \S3.7]{JS}
for standard functions on the line \(\Re s=1\) and their pole
criterion \cite[II, \S\S3.3, 3.6]{JS}
for unitary cuspidal pairs. Away from the poles the products are
nonzero on this line by Shahidi \cite[Theorem~5.2]{Sh}. We take
\(S\) to contain the archimedean and ramified places.
Enlarging \(S\) preserves the orders at one, since the Satake
eigenvalues of each unitary cuspidal factor at a remaining place
have modulus strictly less than \(q_v^{1/2}\)
by \cite[I, Corollary~2.5]{JS}.
\end{enumerate}

For any finite set of prescribed places,
\S\ref{sec:7} constructs matching tests with one additional Iwahori place.
Section~\ref{sec:8} shows that failure of a matching spectral family on the triality group
would make a nonzero finite power sum decay at every exponential rate. Section~\ref{sec:9}
turns a surviving family into a weak list and uses uniqueness to remove the auxiliary place.
The passage to a list covers residual and properly induced families on the orthogonal side.

\section{Comparison of regular elliptic terms}\label{sec:7}

\subsection{Root data and the regular elliptic identity}\label{sec:7.1}

The frequency count of Section~\ref{sec:3} will no longer occur.
In \S\S\ref{sec:7}--\ref{sec:9} let \(J_0\) be split adjoint \(\mathrm{PGSO}_8\) over \(F\),
with pinned triality \(\vartheta\). For the other groups \(J\) set \(\vartheta=1\).
The twisting character is trivial throughout. We equip
\([J]=J(F)\backslash J(\mathbb A_F)\) with Tamagawa measure.
Write \(E_J(f)\) for the integral over \([J]\) of the diagonal
\[
            \sum_{\gamma\in J(F)}f(x^{-1}\gamma\vartheta(x))
  \tag{22}\label{eq:22}
\]
restricted to strongly regular semisimple elliptic \(\gamma\vartheta\). Below the supports
will make this restriction automatic. Write \(S_J\) for the stable regular elliptic term on
an ordinary group, with the factor \(\tau(J)\) in front of the sum of stable orbital
integrals for Tamagawa torus measures.

The point of the second comparison in Chao and Dai
\cite[\S\S3--7]{CD} is to eliminate the orthogonal group. Its stable
term occurs with the same coefficient in triality and in the ordinary
comparison for \(G_2\). We must therefore obtain the same test on that
group by both routes. The resulting identity \eqref{eq:25}
has just one negative contribution, from \(\mathrm{PGL}_3\).
Section~\ref{sec:8.2} will exclude its spectral parameters.

We use M\oe glin and Waldspurger \cite{MW}, abbreviated MW, for the
comparison, the measures and the transfer factors throughout.
References to I are to the first volume and those to VI and VII to
the second. For the original elliptic formula see Kottwitz and Shelstad
\cite[\S\S6.1, 7.3 and \textup{(7.4.4)}]{KS}, and for the sign
correction see \cite[\S\S5.2--5.4]{KSc}. In particular we fix the
relative factors of MW I.2.1--2 and the transfer of I.2.4 on
\emph{all} matching classes, including nonsplit classes at spherical
places. The split calculation below determines only a scalar within
this convention.

We use the product formula of MW VI.3.6--7, the coefficient \(i\)
of VI.5.1 and the unweighted, strongly regular elliptic case of
VII.3.3--5, in particular VII.3.4(1).

For each rational invariant the comparison sums \(i(J,J')S_{J'}\)
over matching elliptic data and stable classes. On the source,
unfolding \eqref{eq:22} gives the volume of the rational centralizer
quotient times the orbital integral. On the stable side the descent
centralizer is a torus. Its unipotent distribution is evaluation at one
times the torus volume, which cancels the inverse torus Tamagawa number
in VII.3.4(1). This leaves \(\tau(J')\) with Tamagawa torus measures.
The local discriminants of a rational element have product one.

For fixed translation length and a finite sum of tests, we take one
set of places in VII.3.3 large enough to contain
\(S(X)\) for each contributing rational invariant \(X\). There are finitely many for fixed
supports since the semisimple quotient is affine and its rational points in an adelic
compact are finite. On the source side the twisted quotient is the quotient of the
coinvariant torus by the fixed Weyl group. On the target side the maps of such quotients are
finite. The exceptional parameters in VII.3.3 are excluded by the trivial valuation
stabilizer at \(v_0\) proved below. The invariant has trivial geometric Weyl stabilizer, so
its rational marking is determined by that invariant. The same holds on each target, and
VII.1.7(3) gives \(S(X')\subseteq S(X)\).

Two features of this specialization are important. The reduction of the set of
places in VII.2.5, which uses the weighted fundamental lemma, is unnecessary with this
choice of places. In the proof for large sets of places in VII.5--8, the nonstandard
comparison in VII.5.9 concerns the simply connected derived covers of the descent
centralizers. Both groups there are trivial for tori, and the comparison is evaluation at
one. Thus the use of the regular elliptic identity involves no singular-class stabilization
assumption.

\paragraph{Elliptic data.} Write \(T_0\) for the pinned torus of \(J_0\) and
use the simple coroot basis of \(\widehat J_0=\mathrm{Spin}_8(\mathbb C)\), central node
first. The fixed dual torus has coordinates \((u,t,t,t)\). The quotient
\[
          \eta:T_0\longrightarrow T_0/(1-\vartheta)T_0
\]
on cocharacters keeps the central coordinate and sums the three outer coordinates.
Placing the outer sum in one coordinate gives an integral section, hence
surjectivity on split points and on units. On the connected fixed torus
the three outer coordinates agree, so the restriction has determinant
three. Both descriptions use the permuted simple-root basis on the
adjoint group.

Semisimple elements of the dual coset can be represented by \(s\widehat\vartheta\) with
\(s=(u,t,t,t)\) and have connected centralizer (the simply connected case of the twisted
semisimple centralizer theorem, \cite[\S1.1]{KS}). The map \(1-\widehat\vartheta\) permutes
the three nonidentity elements of the center. Thus every transporter centralizing modulo the
center can be corrected by a central element to centralize exactly. The Weil action is inner
on the centralizer, the data are split, and the outer stabilizers are trivial.

We write \((x,y)\) for \(u^xt^y\). The restricted positive roots have simple roots
\(\alpha=(-1,2),\ \beta=(2,-3)\), short and long respectively. The long roots
\(\beta,3\alpha+\beta,3\alpha+2\beta\) are fixed and contribute for value one. The short
roots \(\alpha,\alpha+\beta,2\alpha+\beta\) have three-element orbits and contribute for
cubed value one. The fixed spaces on the root orbits follow directly by cyclic permutation
of root lines. Ellipticity requires rank two. Two long roots force all roots. With one long
root move it to \(3\alpha+2\beta\), giving \(u=1\) and then \(t^3=-1\) from a short root.
With no long root two short roots force \(t^3=u^3=1\). A cube root multiplying \(t\) is
absorbed by twisted conjugation. Inversion identifies the two primitive choices of \(u\). We
get the following groups, where \(\zeta\) is a primitive cube root of unity.

\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lll@{}}
\toprule
\(s\) in two coordinates & Simple roots of dual centralizer & Group \(J_i\) \\
\midrule
\((\zeta,1)\) & \(\alpha,\alpha+\beta\) & \(J_1=\mathrm{SL}_3\) \\
\((1,1)\) & \(\alpha,\beta\) & \(J_2=G_2\) \\
\((1,-1)\) & \(\alpha,3\alpha+2\beta\) & \(J_3=\mathrm{SO}_4\) \\
\bottomrule
\end{tabular}
\end{center}

The respective root indices are \(1,1,2\), with both roots primitive in the last pair. The
eight vector weights restrict to zero twice and the six short roots. Thus the vector
representation \(r\) restricts on \(\widehat J_1\) to \(\mathrm{Ad}\) and on \(\widehat
J_2\) to \(1\oplus 7\). The proper ordinary elliptic centralizers in dual \(G_2\) are the
orthogonal pair and the long \(A_2\), by the same root test with all values required to be
one. They give \(J_3\) and \(J_4=\mathrm{PGL}_3\) (root index three). On \(\widehat J_4\)
the weights give \(1^{\oplus2}\oplus 3\oplus 3^\vee\). No proper elliptic datum occurs for
\(J_4\), since centralizers in \(\mathrm{SL}_3(\mathbb C)\) are connected and each proper
one has positive-dimensional center. We take the product Weil sections on all split paths.

The dual centers determine the coefficients in the two formulas.
In the order of the table, MW VI.5.1 gives \(1,1,1/2\) in triality. The center
of \(\mathrm{Spin}_8\) has order four and trivial intersection with the connected fixed
torus, so the two source component orders cancel. The split center kernels \(\ker^1\) vanish
by Chebotarev, and the targets have dual center orders \(1,1,2\). For ordinary \(G_2\) the
coefficients are \(1,1/2,1/3\) in the order \(J_2,J_3,J_4\), including the identity. Its dual has trivial center and
connected semisimple centralizers, so there is again no outer stabilizer. The two embeddings
for \(J_3\) coincide because \(s(1,-1)\) and triality commute and have coprime orders, hence
centralizing their product is equivalent to centralizing both.

\paragraph{Normalization of transfer factors.} All split arrows admit a rational matching
pair on the pinned split tori, chosen off the finitely many root and Weyl fixed loci, also
after cubing in triality, and with every orbit root norm different from \(\pm1\). These are
finitely many exclusions on a split torus, so their reductions also hold outside finitely
many places. This verifies (Hyp) and the almost-everywhere conditions
of MW VI.3.6. This pair fixes the normalization and need not
contribute to the rational elliptic sum. For this pair we take the pinned
Borels, trivial split \(\chi\)-data and product Weil sections. The splitting and conjugating
cochains are trivial, the two torus embeddings have trivial comparison cocycle, and the root
factors are one. In VI.3.6 the torus coordinate is rational, hence trivial in the adelic
pairing modulo rational points. Thus the global value is one.

On this pair the hyperspecial normalization of MW I.6.3 gives one by
the same split calculation, also at small residue characteristic.
The product of these local factors and the complex split factor has
the relative factors prescribed in VI.3.7. Its ratio to the global
factor is therefore constant, and evaluation on our pair makes this
constant one. A split pair alone cannot distinguish opposite relative
characters. At nonsplit spherical
classes we use the fundamental lemma in this same MW normalization.

With product sections one can work on the split target itself. If using auxiliary
extensions, the maps \(\mathrm{GL}_3\to\mathrm{PGL}_3\) and \(\{(a,b)\in\mathrm{GL}_2^2:\det
a=\det b\}\to\mathrm{SO}_4\) have split scalar kernel, trivial auxiliary character and
surject on rational and local points by Hilbert 90, also on the corresponding tori.
Integrating in stages cancels the scalar kernel.

For MW I.2.4 use full square-root discriminants. On the split torus let
\(d_v=|\det(1-\vartheta\mid\mathfrak t/\mathfrak t^\vartheta)|_v\), equal to \(|3|_v\) in
triality and one otherwise. The transfer prefactor is \(d_v^{1/2}\). The toral part of the
discriminant gives another \(d_v^{1/2}\). Transporting the target torus density back by the
isogeny to the fixed torus multiplies its lattice density by \(d_v\), dividing the source
orbital integral by \(d_v\). Equivalently the image of \(1-\vartheta\) on the outer lattice
is the saturated sum-zero lattice. Thus the three contributions are
\(d_v^{1/2}d_v^{1/2}/d_v=1\). They must be retained separately above
3 and at the complex place, where the absolute value is the squared
modulus.
All centralizers encountered on the auxiliary support are connected. We include group
measures in the tests, so changing group Haar measure and inversely rescaling the test has
no effect.

\subsection{Matching functions at every place}\label{sec:7.2}

Fix a finite set \(D_0\) of finite places where \eqref{eq:20} is required.
The single auxiliary place \(v_0\notin D_0\) has residue characteristic
\(>3\). Away from \(v_0,\infty\) we take arbitrary spherical Hecke
tests, the unit almost everywhere. In the hyperspecial normalization
of MW I.6.3, restriction of the normalized Satake polynomial to the
indicated dual subgroup gives transfer on all strongly regular classes
by the unweighted twisted spherical fundamental lemma
\cite[\S2.8, Theorem~2]{LMW}, \cite[\S\S1.1, 2.2]{LW}.
The first reference reduces the assertion for spherical functions to
the unit elements. The second settles the outstanding toral case,
so this includes the places above 2 and 3. Our spherical unit is
\(1_K/\mathrm{vol}(K)\).

The Iwahori translations of \cite[\S4]{CD} will force ellipticity by
excluding every proper invariant parabolic on the rational support.
At \(v_0\) put \(q=q_{v_0}\) and fix pinned Iwahoris \(I\). We choose a strictly dominant
integral triality-fixed cocharacter \(L\). On the targets take the dominant representatives
\(L'\) of the images of \(wL\), \(w\in W_{J_i}\backslash W_{J_0}^{\vartheta}\), with the
corresponding ordinary rule on the second step. The full fixed Weyl group is that of
\(G_2\). We require regularity on all targets. For each orbit \(\mathcal{O}\) of the simple
roots under the automorphism on each group, let \(\lambda_{\mathcal{O}}\) be an integral
multiple of the sum of the corresponding fundamental weights lying in the character lattice.
We also require \(\langle w\lambda_{\mathcal{O}},L'\rangle\ne0\) for all fixed Weyl elements on that
group, including the source with \(L'=L\). These exclude only finitely many proper lines in
the fixed plane. Indeed the orbit sums are nonzero invariant weights and the map from the
fixed plane to each target plane is an isomorphism over \(\mathbb Q\).

On a ray \(L'\) use for \(N\ge1\)
\[
 F_{J,L',N}=
    q^{-N\langle\rho_J,L'\rangle}\frac{1_{I t_N I}}{\mathrm{vol}(I)},
 \qquad t_N=L'(\varpi^N),  \tag{23}\label{eq:23}
\]
where \(2\rho_J\) is the positive root sum. The transfer is the sum over the indicated rays,
each with coefficient one. Here is the local calculation. For the compact torus \(T_c\) of
the pinned torus \(T_J\), the map
\[
 (I\times T_c)/T_c\to It_NI,\quad [i,u]\longmapsto i^{-1}t_Nu\vartheta(i),
 \qquad a(i,u)=(ai,au\vartheta(a)^{-1})
\]
is injective. Raising \(t_Nu\vartheta\) to the order of the automorphism gives a regular
torus element of valuation a multiple of \(NL'\). Any transporter normalizes the torus and
fixes the regular valuation, hence belongs to the torus. Its valuation is fixed, so it lies
in \(T_J^\vartheta(F_{v_0})T_c\).

In the Iwahori factorization remove the compact torus in the first variable, leaving the
identity differential in the other torus coordinate. In root directions the determinant of
\(\vartheta-\mathrm{Ad}(t_Nu)^{-1}\) has modulus \(q^{N\langle2\rho_J,L'\rangle}\), from the
positive root orbits, since on each orbit all valuations have the same strict sign.
The same power of the residue cardinality counts the right cosets in
the double coset. Indeed in \(I\cap t_N I t_N^{-1}\) the torus and
negative root subgroups are unchanged, while each positive root
\(\alpha\) contributes index \(q^{N\langle\alpha,L'\rangle}\).
Thus the compact open image has full volume. This is the translation
length formula of \cite[\S\S1.6--1.7, 7.8]{HKP}.
The integration domain for conjugators modulo the centralizer is
the image of \(I\). The orbital integral with centralizer compact volume one is
\(q^{-N\langle\rho_J,L'\rangle}\) before discriminants. The root discriminant cancels this
exactly. The phase is one on split tori by the pinned split calculation in \S\ref{sec:7.1}.

The quotient torus has arbitrary unit part by surjectivity of \(\eta\) on units. Pinned
lifts of fixed Weyl elements are fixed by the braid relations. They and torus conjugations
account for all matches by the same transporter argument. Each stable class here has one
local class by Hilbert 90 for its split centralizer. This proves the transfer assertion,
also showing that the other classes give zero. On ordinary targets additivity of length on a dominant ray
implies \(F_{J,L',N}=F_{J,L',1}^{*N}\), and the latter generator is invertible in the
Iwahori algebra by the quadratic relations. Consequently on any admissible local
representation \(\sigma\) the trace of the sum is a finite power sum \(B_\sigma(N)=\sum_j
b_j z_j^N\), \(z_j\ne0\), with
\[
                  B_\sigma(0)=(\#\text{ rays})\dim\sigma^I.  \tag{24}\label{eq:24}
\]
This is evaluation of a power sum, with no assertion about an elliptic identity at zero.

At the complex place the transfer of a smooth compactly supported
spherical test is obtained by restricting its transform along the dual
Cartan inclusion, multiplying by a positive constant depending only on
measures, and applying spherical Paley--Wiener inversion.
The restriction is Weyl invariant of finite
exponential type and rapidly decreasing on imaginary strips since the Cartan map is a real
injection. To verify matching, write the normalized Borel integral for the trace on
principal series in the compact model. For inducing character \(\psi\) pulled back from the
quotient torus it integrates
\[
    \delta_B(t)^{1/2}\psi(t)\, f(k^{-1}tn\vartheta(k))
\]
against \(dt\,dn\,dk\), with triality acting by pullback on the compact model. Push the
compactly supported torus density down to the quotient torus. At regular \(t\vartheta\)
change the unipotent variable by \(u^{-1}t'\vartheta(u)=t'n\), with
\(t'=tx^{-1}\vartheta(x)\) and \(x\in T_J^\vartheta\backslash T_J\). In increasing root
height this is triangular with invertible diagonal \(\vartheta-\mathrm{Ad}(t')^{-1}\).
Pairing opposite root spaces shows its determinant modulus times \(\delta_B(t')^{1/2}\) is
the root square-root discriminant. This identifies the pushed density with the normalized
orbital integral up to a fixed positive measure constant.

All tori are split here. For nonzero angular characters the principal series traces on both
sides vanish by compact invariants. For angular weight zero the constant vector is fixed by
the automorphism and the trace is the spherical transform, including at reducible
parameters. Fourier uniqueness on the quotient torus gives equality of
the pushed densities, hence matching on regular classes by continuity.
In a composite transfer the intermediate torus density enters once
in each direction, so the two measure constants multiply to the direct
one. We use the
finite-dimensional spherical Paley--Wiener theorem as
stated by \'{O}lafsson and Wolf~\cite[Theorem~3.4]{OW}.
For its classical origin see Gangolli~\cite{Ga}.

Thus the direct transfer to \(J_3\) agrees with the composite at
every place. At spherical finite places both Satake restrictions
use the same dual embedding, with the fundamental lemma accounting
also for nonsplit classes. At the auxiliary place the first step to
\(G_2\) uses one ray, so the second step gives exactly the direct
rays, each once. At infinity the preceding density calculation gives
the same scalar. The auxiliary valuation ensures strong regularity
in every source group along these paths.

\subsection{Eliminating the stable terms}\label{sec:7.3}

For \(\mathrm{SL}_3\) the only proper elliptic data are tori of cyclic cubic extensions.
Indeed the connected centralizer of a proper block type in \(\mathrm{PGL}_3(\mathbb C)\) has
a central torus. A disconnected centralizer requires the three eigenvalues up to scalar to
be \(1,\zeta,\zeta^2\), and ellipticity requires the cyclic permutation
action. Such an extension is abelian. By class field theory and class
number one, \(\mathbb Q(i)\) has no nontrivial everywhere unramified
abelian extension, so some finite place ramifies.

If the extension is nonsplit at \(v_0\), its torus misses the auxiliary
support. Otherwise choose a finite ramified place \(w\ne v_0\) and let
\(E/k\) denote the cyclic cubic extension of local fields. The stable class is a single
\(\mathrm{GL}_3(k)\)-orbit, splitting under \(\mathrm{SL}_3(k)\) according to
\(k^\times/N_{E/k}E^\times\) by the determinant of the conjugator. The extension is totally
ramified, so its residue degree is one and
\(v_w(N_{E/k}(\varpi_E))=f(E/k)v_E(\varpi_E)=1\).
Thus each of the three classes has a unit representative. Conjugating
by the corresponding diagonal units preserves the spherical test by
Cartan decomposition. We transport a single centralizer Haar measure
by these conjugations, so the three orbital integrals are equal.
In MW I.2.2 their relative factors are given by the endoscopic
character pairing (compare \cite[Theorem~5.1.D]{KS}).
The fixed diagonal classes in the dual torus modulo scalars form the
group of order three generated by \(\operatorname{diag}(1,\zeta,\zeta^2)\).
The endoscopic element therefore gives a nontrivial character.
Either generator sums to zero against three equal integrals.
Hence \(S_1=E_1\), and \(S_4=E_4\) by the absence of proper data.

Writing \(f_i\) for the transfers and suppressing their arguments, the two regular elliptic formulas give
\[
 E_0=S_1+S_2+\tfrac12 S_3,\qquad E_2=S_2+\tfrac12 S_3+\tfrac13 S_4.
\]
Eliminating the common \(S_2+\tfrac12 S_3\) gives
\[
              E_0(f)=E_1(f_1)+E_2(f_2)-\tfrac13 E_4(f_4).  \tag{25}\label{eq:25}
\]
The identity extends by linearity to finite sums of matching pure tensors.

\section{Isolation of the spherical datum}\label{sec:8}

\subsection{Compact support of the diagonal and a height bound}\label{sec:8.1}

To detect a spectral family we need the full diagonal to be elliptic
on the support. The regular auxiliary translation enforces this as
its length grows. In \eqref{eq:23} let \(N\) grow. Allow any fixed extra finite spherical supports away from
\(v_0\) and logarithmic Cartan radius at infinity at most \(\varepsilon_0N+O(1)\), with
\(\varepsilon_0>0\) sufficiently small, uniformly over the finitely many groups. All
following height slopes are independent of those fixed supports and additive constants.
Thresholds for \(N\) can depend on them.

Any rational contributor to \eqref{eq:22} is strongly regular by the auxiliary place. If its
twisted centralizer contains a nontrivial rational split cocharacter, the cocharacter
defines a proper rational parabolic preserved by the twisted element. Conjugate to a
standard parabolic. Its type must be invariant under \(\vartheta\), so by self-normalization
the rational element lies after conjugacy in \(P_{\mathcal{O}}\vartheta\), where
\(P_{\mathcal{O}}\) omits an orbit of simple roots.

We show directly that this last possibility never occurs. Extend the highest weight
representation of weight \(\lambda_{\mathcal{O}}\) to the coset by fixing a rational highest
weight vector under the automorphism. The element acts on the highest line by \(a\in
F^\times\). At \(v_0\), after putting it in the form \(t_Nu\vartheta\), the transported
parabolic contains the regular power, hence the pinned torus. Its Weyl coset is fixed, so
the minimal representative \(w\) is fixed. On the corresponding extremal line
\[
                 \operatorname{ord}_{v_0}a=N\langle w\lambda_{\mathcal{O}},L'\rangle .
\]
The right side has modulus at least \(N\). The product elsewhere of
\(\max(|a|_v,|a|_v^{-1})\) is at most \(\exp(C\varepsilon_0 N+O(1))\), by bounding the
matrix and its inverse on the supports. This contradicts the product formula for small
enough \(\varepsilon_0\). Thus the full diagonal is the regular elliptic diagonal.

In adelic Siegel sets write \(x=bak\) with \(b\) in a compact part of the minimal parabolic,
\(k\) compact (absorbing finitely many finite representatives), and \(a\) in the real split
component. Let \(Y_0\) be the logarithm of \(a\) in adelic absolute values and
\(t_i=\langle\alpha_i,Y_0\rangle\ge-C\). We use the same positive integral multiple
\(\lambda_i\) of each fundamental weight, clearing lattice denominators, and a rational
highest weight vector \(v_i\). The support bound on the connected part
\(x^{-1}\gamma\vartheta(x)\) gives
\[
 e^{\langle\lambda_i,\vartheta Y_0\rangle}
       \prod_v\|a_v^{-1}b_v^{-1}\gamma v_i\|_v
       \le \exp(C_1N+O(1)).
\]
The factor \(a^{-1}b^{-1}a\) and its inverse are bounded by the positive-root inequalities.
In a rational weight basis the product formula on a nonzero coordinate of \(\gamma v_i\)
gives a lower bound \(\gg e^{-\langle\lambda_i,Y_0\rangle}\) for the product. Hence the
coordinates of \(\vartheta Y_0-Y_0\) are \(O(N)+O(1)\), using their sum zero around each
orbit.

If \(\gamma\) is outside the maximal parabolic omitting \(i\), a nonhighest coordinate is
nonzero. Every nonhighest weight differs from \(\lambda_i\) by a positive sum containing
\(\alpha_i\), since the other simple lowering operators kill \(v_i\). The lower bound then
gains a factor \(\gg e^{t_i}\). Thus \(t_i\le C_2N+O(1)\) in that case. If any \(t_i>C_0N\)
for sufficiently large fixed \(C_0\), every \(t_j\) in the same orbit is too large and
\(\gamma\in P_{\mathcal{O}}\), which was excluded. Consequently one integrates the full
kernel on the compact image \(X_{J,N}\) of \(\max t_i\le C_0N\). This uses ordinary
reduction theory for Siegel sets and heights, as in
\cite[I.2.1--2, pp.~18--23]{Spe}.

\subsection{Incidence of spectral families}\label{sec:8.2}

Let \(c_v\) be the class in \(\widehat J_0\) obtained by projecting \(c(\rho_v)\) to
\(\mathrm{PGL}_3(\mathbb C)\) and using the first inclusion of \S\ref{sec:7.1}. Denote the
corresponding spherical infinitesimal parameter at infinity by \(\lambda_0\), and the Weyl
group of \(J_0\) by \(W_0\). All spectral parameters of the targets will be mapped into the
source by the same dual inclusions as their transfers. We use the Langlands spectral
decomposition on \(J_0,J_1,J_2,J_4\), with fixed vectors spherical except for \(I\) at
\(v_0\). We normalize induction so that the same parameter describes
each spherical transfer. A family consists of a Levi, a discrete
representation \(\sigma\) extended trivially on the split real component, and all norm
twists \(z\) of that representation. For the full group there is no twist variable. In the
compact model the specified invariants are independent of \(z\). In spherical Cartan
coordinates, before taking Weyl orbits, the infinite and finite parameters have the form
\[
             \nu=\nu_\sigma+A z,\qquad c_{\sigma,v}(z)\quad(v\ne v_0,\infty).
\]
The first map has injective real linear part, since the split twist space embeds in the Levi
Cartan complementary to its derived directions and then into the source Cartan. Each regular
class polynomial of the second is a finite exponential sum in real linear forms on \(z\), by
normalized Satake. Call the family incident if for \emph{one complex} \(z\)
\[
    \nu\in W_0\lambda_0,\qquad c_{\sigma,v}(z)=c_v\quad(v\ne v_0,\infty).
  \tag{26}\label{eq:26}
\]
On the unitary axis real parts of \(\nu\) are uniformly bounded by the spherical boundedness
criterion of Helgason and Johnson~\cite[Chapter~IV, Theorem~8.1]{Hel} (the convex hull of the Weyl orbit of the half-root sum in restricted
coordinates). Only finitely many families meet a fixed bound on \(\|\Im\nu\|\) there. In
fact the complementary split and derived coordinates bound both the twist and the discrete
parameter. Compact invariants restrict the Levi levels by Iwasawa decomposition, taking the
normal core of the auxiliary Iwahori in the maximal compact if necessary.
At fixed level and compact type the discrete spectrum has finite
multiplicity in bounded infinitesimal-character ranges
\cite[pp.~473--475]{Mu}. We use the spectral decomposition of
\cite[VI.2.1--2, pp.~259--263]{Spe} along its unitary integration axes.

We apply the restriction argument of \cite[\S8 and Remark~9.2]{CD}.
To produce an incident cuspidal representation on \(J_1\), take a nonzero
factorizable spherical cusp vector of \(\rho\), nonzero at \(y\). By class number one
multiply \(y\) on the left by a rational diagonal matrix making its determinant a unit at
every finite place. On the right remove the determinant by a compact diagonal element at
each finite place and a scalar at infinity. The restriction to \(\mathrm{SL}_3\) is
therefore nonzero. It is cuspidal since the unipotent radicals agree, and spherical with the
projected Hecke parameters by restriction of normalized Borel induction. At infinity the
center and \(\mathrm{SL}_3(\mathbb C)\) generate \(\mathrm{GL}_3(\mathbb C)\). A cuspidal
constituent gives \eqref{eq:26}.

On \(J_4\) there are no incident families, and on \(J_1,J_2\) only cuspidal representations
of the entire group can be incident. To see this, use cuspidal support with shifts,
including for any residual discrete representation, by Langlands' automorphic subquotient
theorem~\cite[Proposition~2]{Lan}. At a spherical place taking compact invariants is exact and Iwasawa
identifies the invariants in an induction with the Levi invariants. Thus the Satake
parameter is the image of the Levi parameter. For \(J_4\) the vector restriction gives the
degree-three representation and its dual plus two trivial characters, using the general
linear cuspidal support also for proper inductions. For a torus the vector restriction
consists of characters. For the two-by-one Levi of \(J_1\), with blocks \(U,\xi\) up to
common scalar, it is
\[
        1\oplus\mathrm{Ad}(U)\oplus U\xi^{-1}\oplus U^\vee\xi.
\]
For the maximal Levis of \(J_2\), the seven-dimensional part restricts, in the two cases, to
\[
 U\oplus U^\vee\oplus\det U\oplus(\det U)^{-1}\oplus1,
 \qquad U\oplus U^\vee\oplus\mathrm{Ad}(U).
\]
These are \(\mathrm{GL}_2\) Levis. For the long simple dual root take the basis
\((1,-1),(-1,2)\) of weights of \(U\), for the short root take \((0,1),(1,-1)\). The
differences are the simple roots and the formulas follow by the list of short roots. There
is also the extra trivial line in \(r\). The Gelbart--Jacquet lift~\cite[\S3.7 and Theorem~9.3]{GJ} gives the
required list for \(\mathrm{Ad}(U)\), including its isobaric decomposition in the dihedral
case. Central twists are allowed throughout. Each excluded case would give a weak list with
a character, contradicting \S\ref{sec:6}.

\subsection{Exact vanishing on bounded spectral sets}\label{sec:8.3}

Suppose there is no incident family on \(J_0\). Following
\cite[\S8]{CD}, we will contradict \eqref{eq:25} by separating
the prescribed parameter from any finite set of nonincident families
on the four groups. We construct a common multiplier
\(m(\nu,c)\), equal to one at \((\lambda_0,(c_v))\) and zero on the \emph{entire graphs} of
those families. For a family and an orbit point \(\lambda'\in W_0\lambda_0\) outside its
affine plane, take a linear affine equation of the plane nonzero there. Otherwise use the
unique \(z'\) with \(\nu_\sigma+Az'=\lambda'\). Since incidence asks for just one complex
point, equality at all the finite places in \eqref{eq:26} would already
give incidence at this point. Thus there is a place \(v\) of disagreement
and a regular class function
\(P\) separating its finite class from \(c_v\). With a real left inverse \(B\) of \(A\)
we take
\[
            P(c_v^{\mathrm{var}})-P(c_{\sigma,v}(B(\nu-\nu_\sigma))).
\]
This vanishes on the graph and is nonzero at the prescribed orbit point with target finite
classes. A single linear combination of these equations is nonzero at every orbit point by
avoiding finitely many hyperplanes. Multiply its Weyl translates in \(\nu\), normalize at
the target, then multiply over the chosen families. Expanding into finite tensors and
averaging the infinite factors over the Weyl group expresses \(m\) using spherical Hecke
polynomials and Weyl-invariant exponential polynomials of real directions with polynomial
coefficients. They have finite exponential type and polynomial growth in strips. In
particular a fixed such multiplier adds a fixed amount to the Paley--Wiener support and does
not change the levels.

We fix the support slope before specifying a decay rate. Let the transform \(h(\nu)\) of a smooth invariant bump in the real Cartan with
arbitrarily small support be normalized to \(h(\lambda_0)=1\) by the approximate identity
limit. We use tests with transform \(m h^N\) at infinity jointly with their finite polynomials,
\eqref{eq:23} at \(v_0\), transferring as in \S\ref{sec:7.2}. The bump is fixed small enough
for the slope \(\varepsilon_0\) of \S\ref{sec:8.1} on all groups. The factors in \(m\)
affect only additive constants. On incident spaces the multiplier is one, apart from the
fixed positive transfer constant \(c_J\).

Here are details justifying the use of this cutoff on the continuous spectrum. For any
desired exponential rate \(B_1\), let \(C_f\) bound the exponential growth rate of the
auxiliary \(L^1\) norms, fixed by \eqref{eq:23}. First take \(R>\|\Im\lambda_0\|\) so large
that \(|h|\le e^{-B_1-C_f-1}\) above \(R\) in the bounded real strip, by rapid decay. Use
the multiplier just constructed for all nonincident families meeting the cutoff on the
unitary axes. On the ordinary \(L^2\) space subtract the actions on incident
representations, extended by zero on the complement, from the test operator. Call the
remainder \(D_N\). Those incident spaces have finite total multiplicity since they are
cuspidal with fixed bounded parameters. For fixed operators on the
left and right from the derived action of the archimedean universal
enveloping algebra, with the formal transpose on the input side, we have
\[
                \|D_{\mathrm{left}}D_N D_{\mathrm{right}}\|_{2\to2}
                           \ll_{B_1,D_{\mathrm{left}},D_{\mathrm{right}}} e^{-B_1N}.
  \tag{27}\label{eq:27}
\]
To see this, work first on the smooth vectors in the spectral
decomposition. The multiplier annihilates each of the selected families
as an operator on its whole representation space, hence also after
composition on either side with a differential operator. On the remaining
families write \(m=\sum_j m_j(\nu)P_j(c)\). For each summand, let \(g\)
have spherical transform \(h\), and write \(f_{\mathrm{base}}\) for the test
with transform \(m_jh\), suppressing \(j\). We include the fixed transfer constant in the latter
factor, and restrict the transforms to the relevant Cartan. The archimedean
function for this summand is
\[
 f_\infty^{(N)} = f_{\mathrm{base}} * g^{*(N-2)} * g ,\qquad N\ge2,
\]
where the middle factor is omitted for \(N=2\). Under convolution
\(D_{\mathrm{left}}\) differentiates only the leftmost factor and
\(D_{\mathrm{right}}\) only the rightmost factor, with the formal
transpose on the input side. Both differentiated factors have fixed
\(L^1\)-norms. Between them the undifferentiated convolution power acts
on the spherical line by \(h(\nu)^{N-2}\). Indeed the first factor
retains its right compact invariance and the last its left compact
invariance. This bounds the operator norm on each remaining fibre by
\[
 C_{m,D_{\mathrm{left}},D_{\mathrm{right}}}
 \exp(C_fN)\exp\!\big(-(B_1+C_f+1)(N-2)\big)
     \ll_{B_1,D_{\mathrm{left}},D_{\mathrm{right}}}e^{-B_1 N}.
\]
Here the fixed finite Hecke operators cost at most their \(L^1\)-norms.
Taking the essential supremum proves \eqref{eq:27}. On \(J_0\) we then compose
on the right with the unitary pullback by \(\vartheta^{-1}\), which
only permutes the derivatives. The resulting twisted kernel has
diagonal \eqref{eq:22}.

For fixed level evaluation on \(X_{J,N}\) costs \(O(e^{C_s N})\) times the \(L^2\) Sobolev
norm of an integer order \(s>\dim_{\mathbb R} J(\mathbb C)/2\). Indeed a fixed chart
translated to such a representative has overlap bounded by the number of rational matrices
in \(xUU^{-1}x^{-1}\) for fixed compact \(U\). In a faithful representation these have
entries in a fixed fractional ideal of \(F\) and complex size \(e^{O(N)}\). Lattice counting
gives the required exponential bound.

Apply this estimate first to the output of \eqref{eq:27} against arbitrary test vectors. By
duality the kernel row and its weak derivatives through order \(s\) have \(L^2\) norm
\(O(e^{(C_s-B_1)N})\), using the right derivatives in \eqref{eq:27}. Apply evaluation again
to the row. Smoothness follows also from local finiteness of the original kernel and the
smooth finite rank subtraction. The integrated diagonal error is \(O(e^{(2C_s-B_1)N})\) by
finite volume. The exponent \(C_s\) is fixed before choosing \(B_1,R,m\), by the slope
assertion of \S\ref{sec:8.1}.

The omitted tails of incident kernels outside \(X_{J,N}\) decay faster than \(e^{-BN}\) for
any prescribed \(B\), since their vectors are in fixed finite dimensional spaces of smooth
cusp vectors on Siegel sets and their matrix entries grow at most as \(e^{C_f N}\). We can
therefore replace their integrals by full traces. Taking \(B_1>B+2C_s+1\), \eqref{eq:25}
implies
\[
      \sum_{J=J_1,J_2}\ \sum_{\sigma\ {\mathrm{incident}}}
               c_J m_J(\sigma) B_{\sigma_{v_0}}(N)=O_B(e^{-BN})
  \tag{28}\label{eq:28}
\]
with positive multiplicities \(m_J(\sigma)\). The power sum in
\eqref{eq:28} is independent of \(B\), as in \cite[\S8]{CD}.
A finite power sum with nonzero bases satisfying this estimate for
every \(B\) vanishes identically. Indeed, after collecting equal bases,
apply the inverse Vandermonde matrix to consecutive values.
At zero \eqref{eq:24} makes the sum strictly positive since \(J_1\)
contributes. We have evaluated only the power sum at zero. The
geometric identity was used only for sufficiently large positive
translation lengths. This contradiction proves incidence on \(J_0\).

\section{\texorpdfstring{F\kern0.04em r}{Fr}om incidence to the degree-eight lift}\label{sec:9}

Incidence gives the required parameters on the adjoint group, but
the family may still be induced or residual. To apply doubling to
its cuspidal support we first pull back the inducing representation
to the orthogonal group.

Let \(p:\mathrm{SO}_8\to J_0\) be the central quotient corresponding on the dual side to the
vector representation. Take the Levi \(M\), shifted discrete representation \(\sigma_z\) and
parameter of an incident family. Let \(M'=p^{-1}M\). At \(D_0\), at infinity and at all
other spherical places the prescribed invariants of the induction imply Levi spherical
invariants by the compact model.

The map \(p\) need not be surjective on finite local points. To keep
the prescribed spherical vectors after pullback, choose a
pure automorphic vector \(\varphi\) spherical at the required places, nonzero at \(y\). For
a split maximal torus \(T_M\) we have \(M(F_v)=T_M(F_v)p(M'(F_v))\). In fact the boundary to
\(H^1(F_v,\ker p)\) is already surjective on this torus by Hilbert 90 for its split
preimage. The image of \(p\) is open, so by weak approximation there is \(t\in T_M(F)\) with
\(t^{-1}y_v\) in the image at \(D_0\). Surjectivity at infinity allows us to write
\(t^{-1}y=p(x)b\) with \(b_v=1\) at \(D_0\) and infinity, \(x\) supported there. Thus
\[
                  m'\longmapsto\varphi(p(m')b)
\]
is nonzero and automorphic, spherical at those places and almost everywhere.
We take the cyclic module it generates in the category of smooth
finite-adelic representations with archimedean
\((\mathfrak m'_\infty,K_{M',\infty})\)-modules of Harish-Chandra type.
At each finite level the space with fixed infinitesimal character
and compact type is finite dimensional by Harish-Chandra's finiteness
theorem \cite[Theorem~1]{HC} applied on the finitely many arithmetic
quotients (see also \cite[I.2.17]{Spe}). This gives admissibility. A chain of proper
submodules omits the generator, so a maximal proper submodule exists.
The resulting simple quotient retains the nonzero generator.
At the specified finite places and almost everywhere its spherical
character is the pullback. Indeed \(M=B_M p(M')\) on local points by the torus argument, so
restriction of normalized Borel induction is the normalized induction of the pulled-back
character, with a unique spherical line. The same assertion holds over \(\mathbb C\), where
pullback is also surjective on group points and preserves irreducibility.

We pass to cuspidal support with shifts in \(M'\) by the automorphic subquotient theorem
\cite[Proposition~2]{Lan} and
use induction in stages. A Levi of the split \(\mathrm{SO}_8\) has factors \(\prod
\mathrm{GL}_{n_j}\times\mathrm{SO}_{2b}\) with \(\sum n_j+b=4\), omitting an empty factor.
The two choices of end parabolic give the same vector weights. Each general linear
representation contributes its block and the dual block. For \(b=1\) the torus contributes
its character and inverse.

For \(b\ge2\) we use the published doubling theorem of
Cai--Friedberg--Kaplan~\cite[Theorem~0.1]{CFK} on the cuspidal orthogonal
factor. Genericity is unnecessary. The choice of places in its proof is
important here. In the notation of \cite[Theorem~2.1, \S3.2 and
equation~\textup{(3.1)}]{CFK}, the exceptional set consists of the
nonspherical finite places and hence is disjoint
from \(D_0\). If all finite places are spherical we may choose any one
outside \(D_0\). The highly ramified converse-theorem twist is at this
exceptional set. The proof of their Theorem~0.1 therefore gives an
automorphic representation on \(\mathrm{GL}_{2b}\) with the prescribed
standard parameter at \(D_0\) and almost everywhere. At the complex
place it gives the composite of the local Langlands parameter with the
standard map, by \cite[Remark~4.9]{CFK}. We use the cuspidal support of
this particular representation.

For precision about infinity, at every passage to support there is a spherical subquotient
of the induction, hence each inducing block is spherical by exactness of compact invariants.
For a complex spherical representation its Langlands inducing characters have angular weight
zero, since its standard Borel module contains a compact fixed vector. Its radial characters
form the Weyl orbit of the spherical infinitesimal parameter. Induction in stages preserves
that orbit in the larger Cartan. Therefore the complex vector characters of the Levi blocks
combined, including the stated orthogonal lift, have precisely the spherical exponents of
\(r(\lambda_0)\). For the general linear lift the same assertion follows by taking the
spherical subquotient of the induction from its support. This argument uses only spherical
parameters. In particular it does not identify an arbitrary ramified component by
infinitesimal character.

The result is a weak list of degree eight matching at \(D_0\) as well. Its real shifts
vanish by \S\ref{sec:6}. By strong multiplicity one for isobaric representations~\cite[II, Theorem~4.4]{JS}
every choice of \(D_0,v_0\) gives the same list. Varying \(D_0\) gives \eqref{eq:20} at
\emph{every} finite place, including the one above 2. This completes the spherical transfer lemma. By the same uniqueness
\(\widetilde\Sigma\simeq\Sigma\), and \(\det\Sigma=1\) by the adjoint weights.

\section{A lower bound for the adjoint value}\label{sec:10}

\subsection{Cuspidality in the non-self-dual case}\label{sec:10.1}

For the positive product we need the diagonal Rankin--Selberg
function of the lift to have a simple pole. We therefore show that
the isobaric list has just one member.
All constituents of \(\Sigma\) are unramified at every finite place. We compare partial
products with finitely many places deleted whenever using a weak transfer. The pole orders
at one used below are those of unitary cuspidal Rankin--Selberg products.
The pole criterion of \S\ref{sec:6} gives a simple pole precisely for
a pair of dual constituents. Otherwise the value at one is nonzero
by Shahidi \cite[Theorem~5.2]{Sh}. As before, we omit all
ramified places and may delete any further finite set of factors.
In particular
the multiplicity of a constituent is detectable by pairing against its dual.

There are no degree-one constituents by \eqref{eq:21}. A degree-two constituent \(\tau\)
cannot be dihedral, since its quadratic self-twist would be unramified everywhere finite,
impossible over \(F\). The Kim--Shahidi product \cite{KiSh} \(\rho\boxtimes\tau\) is
cuspidal by Ramakrishnan--Wang~\cite[Theorem~A]{RW2}. Indeed \(\rho\) cannot be
a twist of \(\mathrm{Ad}(\tau)\), since this would make it essentially self-dual. But
\[
 L^S(s,\rho\times\widetilde{\rho\boxtimes\tau})
     =L^S(s,\widetilde\tau)L^S(s,\Sigma\times\widetilde\tau)
\]
would have a pole, impossible for degrees three and six.

A degree-three constituent \(X\) must be self-dual, as a distinct dual would leave two
dimensions. Its determinant is quadratic or trivial and therefore trivial. By the converse
to the Gelbart--Jacquet lift for self-dual cuspidal \(\mathrm{GL}_3\) with trivial central
character \cite[Theorem~A]{Ra}, with the quadratic twist forced to be trivial by
the determinant, \(X=\mathrm{Ad}(\tau)\) for a nondihedral cuspidal
\(\tau\) of degree two, which can be chosen unitary. The nondihedral case
of \cite[Theorem~A]{RW2} applies even if \(\tau\) is ramified, since
\(\rho\) is not essentially self-dual. Now
\[
 L^S(s,(\rho\boxtimes\tau)\times\widetilde{\rho\boxtimes\tau})
    =\zeta_F^S(s)L^S(s,\Sigma)L^S(s,X)L^S(s,\Sigma\times X)
\]
would have a double pole instead of a simple pole.

It remains to exclude \(\Sigma=A\boxplus B\) of type \(4+4\).
We follow Gan's pole-order argument
\cite[proof of Theorem~10.1, \textup{(10.2)--(10.3)}]{Gan}
through the two constituent inclusions below. Compare also
Takanashi \cite[Lemma~4.3 and \S5.5]{Ta}.
At every unramified parameter \(V=\mathrm{Ad}(g)\) the multiset identity
of Gan \cite[Corollary~2.3]{Gan}
\[
                 V\otimes V=\wedge^3 V\oplus V  \tag{29}\label{eq:29}
\]
holds. It follows by expanding the eight weights \(1,1,z_i/z_j\ (i\ne j)\), with
multiplicities. Indeed the characters of the two sides are obtained by taking all ordered
pairs of weights and all triples of distinct positions together with the original weights,
respectively. We need no exterior-cube automorphy. Write \(C_A,C_B\) for the weak
exterior-square lifts of \(A,B\) to degree six by Kim~\cite[Theorem~A]{Kim}. Their cuspidal lists are
unitary by the bounded-prime determinant argument of \S\ref{sec:6}, since all their
eigenvalues are products of two of the bounded eigenvalues along those same primes.
Expanding \eqref{eq:29},
\[
\begin{aligned}
 L^S(s,\Sigma\times\Sigma)={}&L^S(s,\Sigma)
  L^S(s,\widetilde A\otimes\omega_A)L^S(s,\widetilde B\otimes\omega_B)\\
  &{}\cdot L^S(s,C_A\times B)L^S(s,C_B\times A),
\end{aligned}
\]
where \(\omega\) denotes determinant. The left side has pole order two if \(A,B\) are
distinct and four otherwise. Each of the last two factors on the right has order at most one
by dimension. Hence \(A,B\) are distinct and \(C_A\) contains \(\widetilde B\), \(C_B\)
contains \(\widetilde A\).

At this point we use the absence of nontrivial quadratic characters
unramified at every finite place of \(F\), followed by a second
exterior square calculation.
If \(B=\widetilde A\), then \(C_A\) contains \(A\), and \(C_A\simeq\widetilde
C_A\otimes\omega_A\) by the exterior pairing and strong multiplicity one. Uniqueness of the
degree-four constituent gives \(A\simeq\widetilde A\otimes\omega_A\). Determinants give
\(\omega_A^2=1\), hence \(\omega_A=1\) by class number one, contradicting distinctness. Thus
both \(A,B\) are self-dual and have determinant one. Write \(C_A=B\boxplus E\) with \(\dim
E=2,\ \det E=1\). The elementary four-variable identity
\(\wedge^2(\wedge^2 A)=\mathrm{Ad}(A)\otimes\det A\) on weights gives
\[
 \frac{L^S(s,A\times\widetilde A)}{\zeta_F^S(s)}
       = L^S(s,C_B)L^S(s,B\times E)\zeta_F^S(s).
\]
The right side has a pole, even if \(E\) splits, while the quotient on the left is regular
and nonzero at one. This finishes the proof of cuspidality.

\subsection{Regularity of the exterior square at one}\label{sec:10.2}

For the rest of this subsection and the next let \(S\) consist of infinity and the prime
over 2. Use \(Z=\zeta_F^S\), \(L=L^S(s,\Sigma)\), \(R=L^S(s,\Sigma\times\widetilde\Sigma)\),
\(E=L^S(s,\Sigma,\wedge^2)\) and \(P=L^S(s,\Sigma,\mathrm{Sym}^2)\). The square functions
after multiplication by \(s(1-s)\) are entire of finite order, by Finis--Lapid~\cite[\S5,
Theorem~5.1 and Lemma~5.2]{FL}.
This choice of \(S\) includes the places over the discriminant. We
determine which square is regular directly.

We use the prime-power square traces of Barez
\cite[\textup{(10)--(11)}]{Ba}, specialized to determinant one.
For \(g=c(\rho_v)^k,\ k\ge1\), put \(a=\operatorname{tr}g,\ t=|a|\). Unitarity gives
\(\operatorname{tr}g^{-1}=\bar a\). The standard trace of \(V=\mathrm{Ad}(g)\) is
\(x=t^2-1\), and \(\operatorname{tr}(V^2)=y=|a^2-2\bar a|^2-1\). Then
\[
 U=\operatorname{tr}\wedge^2 V=(x^2-y)/2=1-3t^2+2\Re(a^3),\qquad
 V_+=\operatorname{tr}\mathrm{Sym}^2 V=(x^2+y)/2=|a^2-\bar a|^2 .
\]
To decide which square has the pole, we average these identities
with the weights of the Euler logarithm. Let \(\mathbb{E}_\sigma\) use weights \(1/(kq_v^{k\sigma}\log Z(\sigma))\) over all
\(v\notin S,\ k\ge1\), for real \(\sigma>1\). They sum to one. The logarithmic series used
here converge absolutely by \(|U|+|V_+|+|x|\ll 1+x^2\) and the diagonal product. Since
\(L(1)\ne0\) and \(R\) has a simple pole,
\[
 \mathbb{E}_\sigma x\to0,\quad
 \mathbb{E}_\sigma x^2\to1,\quad
 \mathbb{E}_\sigma t^2\to1,\quad\mathbb{E}_\sigma t^4\to2
 \qquad(\sigma\downarrow1).
\]
Since \(\Re(a^3)\le t^3\), Cauchy--Schwarz gives
\[
 \mathbb{E}_\sigma V_+\ge\mathbb{E}_\sigma(t^4+t^2)
       -2\sqrt{(\mathbb{E}_\sigma t^4)(\mathbb{E}_\sigma t^2)}.
\]
The lower limit is at least \(3-2\sqrt2>0\). Thus \(\log P(\sigma)\) tends to \(+\infty\)
and \(P\) has a pole. Since \(P\) has at most a simple pole, \(R\) has a simple pole and
\(EP=R\) by self-duality, \(E\) is regular at one.

\subsection{Uniform bounds near the edge of the critical strip}\label{sec:10.3}

Regularity of the exterior square disposes of one possible pole.
To move the standard value to one we also need a derivative bound
with arbitrarily small power loss. We include the diagonal product
over \(\mathbb Q\) in the argument, for every spherical \(\pi\)
considered here, independently of the transfer lemma. For
either diagonal product \(R\) or \(L_{\mathbb Q}(s,\pi\times\widetilde\pi)\), write \(R_0\)
for its finite product including all finite places in this paragraph. For fixed
\(0<\eta<1/4\),
\[
 0\le -R_0'/R_0(1+\eta)\ll_\eta \log(2T).
\]
Indeed complete by the standard Rankin--Selberg factors and remove the simple poles by
\(s(s-1)\). For the Rankin--Selberg functional equation and the
order-one bound on the pole-cleared partial product see
Finis and Lapid \cite[\S4.2]{FL}. For the local theory at finite
places see \cite[Theorem~2.7]{JPSS}, and for bounds in vertical
strips see \cite{RS}. Restoring finitely many local factors and the gamma
factors preserves meromorphic order at most one. After pole removal
the completed function is entire, with zeros in the critical strip
by nonvanishing in \(\Re s>1\) and the functional equation.
Its Hadamard logarithmic derivative has nonnegative real zero sum at \(1+\eta\),
since each zero contributes \(\Re(1+\eta-\varrho)^{-1}\) and the real constant cancels by
the reflection symmetry about \(1/2\) (equivalently pair zeros about that point). The
conductor term is bounded for fixed field and unramified finite parameters, and the gamma
logarithmic derivatives are \(O_\eta(\log(2T))\) because the imaginary parts of the shifts
are \(O(T)\) and their real parts have modulus at most one. Indeed the individual exponents
of \(\pi_\infty\) and of the cuspidal \(\Sigma_\infty\) satisfy the
unitary generic half-bound~\cite{JS,LRS}, and a Rankin--Selberg shift
is a sum of two such exponents. Thus the real parts of the arguments
on the right boundary stay a fixed positive distance from the poles
for each \(\eta>0\), even in the non-tempered case.

For any fixed \(M_0>1\), in \(\log R_0(1+\eta)\) the terms \(q_v^k>M_0\) are bounded by this
logarithmic derivative divided by \(\log M_0\). The other terms are \(O_{\eta,M_0}(1)\) by
the unramified bound \cite[I, Corollary~2.5]{JS}. Taking \(M_0\) sufficiently large for each desired
exponent gives
\[
                    R_0(1+\eta)\ll_{\eta,\varepsilon} T^\varepsilon .
\]
It follows by absolute majorization that the same upper bound holds on the whole line
\(1+\eta+i\mathbb R\) for \(Z,L,R,E\), and for \(L_{\mathbb
Q}(s,\pi\times(\widetilde\pi\otimes\chi))\). At the ramified place of \(\chi\) its latter
local factor is one. All these arguments apply to the duals as well.

For clarity on interpolation, the standard and Rankin--Selberg functional equations and the
exterior-square functional equation of Finis--Lapid~\cite[\S5.1]{FL}, with
Langlands--Shahidi local factors, give on \(-\eta+i\tau\) a bound
\(O_{\eta,\varepsilon}((2T+|\tau|)^C)\) with \(C\) independent of small \(\eta\). At the
complex place the local factors are products of gamma factors of the specified characters or
their pairwise products, so this follows from Stirling's estimate. In the ratio on this
line the numerator has arguments of positive real part and the reciprocals of the
denominator gamma factors are entire.

At the omitted finite place the functional equation of the partial product has a ratio of
the dual local factor at \(1-s\) to the local factor at \(s\) and a conductor monomial. The
local parameters are unramified. Each eigenvalue in a square has modulus
at most \(q_v\), so the ratio is bounded on this line by a constant depending on \(\eta\). The field
discriminant is fixed. The quadratic twist over \(\mathbb Q\) has bounded finite conductor
and bounded real parts in its gamma shifts. It has no pole by determinants.

The same interpolation applies to the pole-cleared diagonal product
over the rationals, as used in Section~\ref{sec:6}.
For each function multiply by \(s(1-s)\) and divide by \((s+2)^m\) with \(m\) large fixed,
then interpolate by Phragm\'en--Lindel\"of for finite order functions on the strip. For
\(|s-1|\le\eta/2\) the left boundary weight is at most \(3\eta/2\), giving
\(T^{\varepsilon+O(\eta)}\). For functions regular at one remove \(1-s\) by the maximum
modulus principle on the boundary of this disk. Choosing \(\eta\) small first and applying
Cauchy's estimate on a smaller disk yields, for any \(\varepsilon>0\) and some fixed
\(r_\varepsilon>0\), the bounds
\[
 \sup_{|s-1|\le r_\varepsilon}
 \big( |(s-1)R(s)|+|E(s)|+|L'(s)|+
        |L_{\mathbb Q}(s,\pi\times(\widetilde\pi\otimes\chi))|\big)
             \ll_\varepsilon T^\varepsilon .  \tag{30}\label{eq:30}
\]
The asserted finite-order and pole information for \(E\) is needed here only for the indicated partial product.

\subsection{A positive product and descent}\label{sec:10.4}

We retain the omission of infinity and the prime above 2 in
\(Z,R,L,E\). In the positive-product argument of Barez
\cite[\S\S4--5]{Ba} the weights serve to exclude a zero. Here we
choose weights to make the derivative error smaller than the lower
bound at a nearby point. At every retained prime power the coefficient
in the Euler logarithm of
\[
                       Z^{31} R^{32} L^{64} E^2
\]
apart from the factor \(1/k\) is
\[
 31+32x^2+64x+2U=1-6t^2+32t^4+4\Re(a^3)
           \ \ge\ 1-8t^2+30t^4\ \ge\ 7/15.
\]
Indeed \(4t^3\le2t^2+2t^4\). The product is at least one for real \(s=1+h>1\). Combining
\(Z(1+h)\ll h^{-1}\) and \eqref{eq:30}, with arbitrarily small losses, gives
\[
                    L(1+h)\gg_\varepsilon h^{63/64} T^{-\varepsilon}.
\]
The strict inequality \(63/64<1\) leaves room for the derivative
error. We take \(h=T^{-a_0}\) with any fixed small \(a_0>0\). The derivative error is
\(O_\varepsilon(hT^\varepsilon)\), strictly smaller if \(2\varepsilon<a_0/64\). Thus
\(L(1)\gg_\varepsilon T^{-\varepsilon}\) after renaming the arbitrary loss. Restoring the
factor at the prime above 2 preserves the lower bound in modulus by the unitary half-bound,
and the full value is positive by real Euler logarithms to the right and continuity.

Finally, with all finite places included, cyclic base change gives
\[
 \zeta_F(s)L_F(s,\Sigma)=L_F(s,\rho\times\widetilde\rho)
     =L_{\mathbb Q}(s,\pi\times\widetilde\pi)
       L_{\mathbb Q}(s,\pi\times(\widetilde\pi\otimes\chi)).
\]
This also follows placewise by splitting, squaring the parameters at inert places, and the
trivial ramified twist factor at 2. Taking residues at one and using \eqref{eq:30} proves
\eqref{eq:18} and hence Theorem~\ref{thm:adj}.

\section{Conclusion and scope of the computation}\label{sec:11}

For imaginary parameters in the deep cusp, even if only the four
signs of the first pair remain, \eqref{eq:17} and Theorem~\ref{thm:adj} bound
the coefficient factor in \eqref{eq:16} by \(O_\varepsilon(T^\varepsilon)\).
Equations \eqref{eq:15}--\eqref{eq:19} and \eqref{eq:19a} give the last row of the table by
summing \(O(\log^2 T)\) boxes. The complementary or bounded-gap bound uses only
\eqref{eq:0.7} and \eqref{eq:0.10}. The involution covers either ordering of heights.
Combining with \S\S\ref{sec:1}--\ref{sec:4} and choosing \(C_*\) once, we obtain
\[
 \sup_g|\phi(g)|^2\ll_\varepsilon T^{3-1/100000+\varepsilon}.
\]
Taking the square root and using \(T\asymp(1+\lambda)^{1/2}\) proves the stated exponent
in Theorem~\ref{thm:main} after rescaling \(\varepsilon\).

The accompanying program \texttt{verify.py} checks the exponent
comparisons by exact rational arithmetic at the vertices of the height
and shell polygons, in both orders of the deep-cusp heights and at the
endpoints of the index intervals. It checks the Jacobian polynomial,
the folded roots, the weight identities in Section~\ref{sec:10.1} and
the positivity polynomial. The lattice counts for \eqref{eq:9c} are
tested at \(p=2,3,5\). The periodic Fourier and grid calculations are
finite examples. The arguments for general primes, the analytic
estimates, the elliptic comparison, spectral isolation and the
automorphic transfer are proved in the text.

\phantomsection
\addcontentsline{toc}{section}{Acknowledgments}
\section*{Acknowledgments}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\clearpage
\phantomsection

\end{document}